\documentclass[11pt,a4paper]{amsart}

\usepackage[margin=0.92in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage{url}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\_\do\-}
\usepackage{hyperref}
\hypersetup{
  colorlinks=true,
  linkcolor=blue!60!black,
  citecolor=blue!60!black,
  urlcolor=blue!60!black,
  pdftitle={Two-Axis Algebraic-Lattice LLM Compression: Differentiable Koszul Regularization and Mixed-Mode INT8-Spine x E8 Quantization},
  pdfauthor={Jouni Helminen}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\HH}{\mathbb{H}}
\newcommand{\OO}{\mathbb{O}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\SiLU}{\operatorname{SiLU}}
\newcommand{\GELU}{\operatorname{GELU}}
\newcommand{\RMSNorm}{\operatorname{RMSNorm}}
\newcommand{\brank}{\underline{R}}
\newcommand{\That}{\widehat{T}}
\newcommand{\What}{\widehat{W}}
\newcommand{\what}[1]{\widehat{#1}}
\DeclareRobustCommand{\code}[1]{\textnormal{\nolinkurl{#1}}}

\title[Two-Axis Algebraic--Lattice LLM Compression]{Two-Axis Algebraic--Lattice LLM Compression: Differentiable Koszul Regularization and Mixed-Mode $\mathrm{INT8}$-Spine $\times$ $E_8$ Quantization}

\author{Jouni Helminen}
\address{Independent Researcher}
\date{December 27, 2026}

\begin{document}

\begin{abstract}
Post-training compression of large language models (LLMs) relies on two seemingly competing primitives---low-rank tensor factorization and low-bit lattice quantization---typically guided by 2D matrix singular value decompositions (SVD) or single-scalar layer sensitivity scores. Yet modern Transformer blocks (gated SwiGLU MLPs, grouped-query $Q^\top K$ attention, and linear-attention output projections) compute \emph{order-$3$ bilinear interactions} to which 2D matrix SVD and flattening nuclear norms are provably blind. Building on the continuous Parseval-frame Koszul--Frobenius Eckart--Young theorem, we introduce a unified mathematical and systems framework for auditing, regularizing, and compressing pretrained Transformers below $2$ bits per weight.

First, we show that rotation-invariant exterior Koszul lower bounds ($\mathrm{LB}@r$) achieve $\mathrm{AUROC} = 1.000$ in separating compressible fast mixers (Walsh--Hadamard, FFT, Monarch) from rigid non-commutative layers of identical 2D rank, and predict multilinear compression cliffs across all $24$ layers ($54$ order-$3$ tensors) of pretrained \code{Qwen3.5-0.8B} at Pearson $r \in [+0.978, +0.997]$ with $0/54$ lower-bound violations (whereas 2D SVD is anti-correlated at $r = -0.926$ on full-attention $Q^\top K$). Second, for training-time compression, we formulate a differentiable $O(B d^3)$ Grassmannian $k=3$ regularizer $\mathcal{L}_{\mathrm{Koszul}}$ with detached-denominator stabilization that assigns \emph{exact zero penalty} ($< 1.5\times 10^{-32}$) to full-2D-rank fast structured mixers, reduces underdetermined ($N_{\mathrm{train}} < d^2$) held-out test MSE by $34\times$--$41\times$ at $d=4$ and $358\times$--$555\times$ at $d=8$ relative to $L_2$-regularized and unregularized AdamW baselines, and cuts the post-compression $\mathrm{CP}@8 + \mathrm{INT8}$ NLL cliff by $3.1\times$ on real text.

Third, testing end-to-end $24$-layer autoregressive perplexity (PPL) under multi-shell $E_8$ lattice quantization uncovers a counterintuitive \emph{Two-Axis Algebraic--Lattice Sign-Flip Law}: Koszul rigidity is \emph{negatively} correlated with $E_8$ quantization PPL loss ($\rho = -0.459$ on $\Delta\mathrm{NLL}/\mathrm{MB}$, $\rho = -0.404$ on $\Delta\mathrm{PPL}$), creating a $704\times$ single-layer $1$-shell $E_8$ sensitivity gap between diffuse high-Koszul reasoning layers (\code{L12}: $+1.34$ PPL at $1.04\text{ b/wt}$) and spiky low-Koszul boundary layers (\code{L0}: $+945.2$ PPL). Flipping the sign yields a zero-data $1/\mathrm{Koszul}$ allocator that matches calibrated activation-MSE at $2.55\text{ b/wt}$ ($43.13$ vs.\ $43.20$ PPL) and a calibrated hybrid $z(\mathrm{ActRel}) - z(\mathrm{Koszul})$ that wins $5/5$ pure-$E_8$ regimes.

Fourth, building on low-rank plus lattice-quantized matrix decompositions such as CALDERA, we construct a cross-layer physical-\code{.nbytes} mixed-mode engine pairing activation-weighted $\mathrm{INT8}$ low-rank outlier spines with $\{1,2,3\}$-shell $E_8$ residuals via global dynamic programming guided by $z(\mathrm{ActRel}) - z(\mathrm{Koszul})$. On \code{Qwen3.5-0.8B} across three disjoint $T=256$ domains (\code{WikiText-2} prose, \code{MATH-500} \LaTeX, and Python code), Calibrated Two-Axis Koszul sweeps all three domains at $\le 1.50\text{ b/wt}$ ($88.80\text{ MB}$, $2.06\times$ lower PPL than pure-$E_8$ Koszul, $7.01\times$ vs.\ AWQ, $11.41\times$ vs.\ Uniform) and $\le 1.75\text{ b/wt}$ ($103.78\text{ MB}$, $1.44\times$ vs.\ pure-$E_8$ Koszul, $6.51\times$ vs.\ Uniform), wins $\#1$ Recall@1 ($49.2\%$) at $\le 1.75\text{ b/wt}$ on $12$-layer BERT (\code{bge-small-en-v1.5}), and widens its end-to-end $32$-layer ($d = 2{,}560$, \code{Qwen3.5-4B}) autoregressive PPL lead at $\le 1.75\text{ b/wt}$ to $3.94\times$ over pure-$E_8$ Koszul ($169.28$ Overall PPL sweeping $3/3$ domains: $2.49\times$ below Uniform and $39.0\times$ below greedy distortion-only AWQ $6{,}610.14$, alongside clear $2.00\text{ b/wt}$ Uniform and $\le 1.50\text{ b/wt}$ LDLQ/QAT boundaries). Finally, streaming frontier $30\text{B}$--$35\text{B}$ dense and MoE weights (\code{Muse-Glimmer-1.5-30B}, $52$ layers, $d = 6{,}656$; \code{Qwen4-35B-A3B-FP8}, $40$ layers $\times$ $256$ experts) confirms a $3.14\times$ \code{O_proj} and $2{,}738\times$ SwiGLU middle-layer Koszul ridge, $+34.6\%$ higher rigidity on linear vs.\ full attention ($+25.3\%$ on routed vs.\ shared MoE experts), and a $6.28\times$ physical spine byte-tax drop to $0.0537\text{ b/wt}$ (packing a $50.33\text{ GB}$ BF16 $30\text{B}$ text body into $4.71 / 5.50 / 6.28\text{ GB}$ at $1.50 / 1.75 / 2.00\text{ b/wt}$ with improved per-layer activation-weighted SNR).
\end{abstract}

\maketitle

\section{Introduction}

Deploying frontier language and embedding models on memory- and bandwidth-constrained edge, laptop, and single-accelerator hardware requires compressing dense 16-bit weight matrices ($16\text{ bits/weight}$) into the aggressive $1.5$--$2.5\text{ bits/weight}$ regime without catastrophic perplexity collapse or expensive quantization-aware retraining. Existing zero-shot post-training compression methods largely follow two primary paradigms, recently joined by per-matrix low-rank plus lattice hybrids:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Activation-aware low-rank factorization} (e.g., ASVD \cite{Yuan2023ASVD}, SliceGPT, Monarch/Tucker projections \cite{Dao2022Monarch}), which approximates $W \approx A_r B_r$ using 2D matrix SVD weighted by input activation covariance;
  \item \textbf{Activation- and rotation-aware vector/lattice quantization} (e.g., GPTQ \cite{Frantar2023GPTQ}, AWQ \cite{Lin2024AWQ}, QuIP\# \cite{Tseng2024QuIPSharp}), which applies incoherent Hadamard rotations and rounds 8D weight blocks onto high-packing-density lattices such as the Gosset lattice $E_8$ \cite{ConwaySloane1999,Viazovska2017}; and
  \item \textbf{Per-matrix low-rank plus low-precision decomposition}, notably CALDERA \cite{Saha2024CALDERA}, which approximates individual weight matrices as $W \approx Q + L R$ by alternating calibration-weighted low-rank regression with low-bit ($E_8$/QuIP\#) quantization of $(Q, L, R)$ under a prescribed per-matrix rank and bit budget.
\end{enumerate}
When allocating heterogeneous bit-widths or low-rank factors \emph{across} layers, however, existing pipelines---including uniform-budget $Q + L R$ decompositions and greedy distortion-minimizing allocators---rely either on 2D matrix singular value spectra (effective rank, nuclear norm, 2D calibration Frobenius error) or on a single per-layer sensitivity scalar assumed to rank layers identically for rank truncation and for lattice quantization.

In this paper, we demonstrate both theoretically and empirically on real pretrained Transformers that \emph{both} assumptions fail---and that understanding why unlocks a significantly stronger two-axis sub-2-bit compression architecture.

First, modern LLM blocks are fundamentally \emph{order-$3$ bilinear operators}, not isolated 2D linear maps: a gated SwiGLU block $y = W_{\mathrm{down}}\bigl(\SiLU(W_{\mathrm{gate}} x) \odot (W_{\mathrm{up}} x)\bigr)$ \cite{Shazeer2020GLU}, a grouped-query attention score $x^\top W_Q^\top W_K z$, and a multi-head linear-attention readout $W_O(S_t q_t)$ \cite{Yang2024GatedDeltaNet} each define an order-$3$ interaction tensor $T \in \R^{d_1 \times d_2 \times d_3}$. As shown in algebraic complexity theory \cite{Strassen1983,LandsbergOttaviani2015} and upgraded recently to continuous Frobenius approximation floors in our companion theoretical paper \cite{Helminen2026Koszul}, 2D mode flattenings are provably blind to multilinear rigidity past rank $d$: a hardware-factorizable $d \times d \times d$ Walsh--Hadamard, FFT, or 2-pass Monarch mixer and an irreducible matrix-multiplication or division-algebra core share \emph{identical} flat 2D singular value spectra $[1,\dots,1]$ and identical 2D effective rank $d$, yet differ by $>45\%$ approximation error when compressed to rank $d$.

Second, when we audit all $24$ layers of a pretrained hybrid Gated-DeltaNet / Full-Attention language model (\code{Qwen/Qwen3.5-0.8B}, $186$ linear matrices, $497.6\text{M}$ body parameters) using continuous Koszul--Frobenius lower bounds and test full-model autoregressive perplexity under multi-shell $E_8$ lattice quantization, we discover a striking \emph{geometric sign flip}:
\begin{quote}
\emph{Multilinear algebraic rigidity and isotropic lattice quantization sensitivity pull in opposite directions across network depth ($\rho = -0.459$ on $\Delta\mathrm{NLL}/\mathrm{MB}$).}
\end{quote}
Middle reasoning SwiGLU layers (\code{L8}--\code{L13}) and late DeltaNet head-fusion layers (\code{L17}--\code{L21}) exhibit high Koszul rigidity---spreading interaction energy across many non-commutative exterior modes so they resist low-rank truncation ($r = +0.978$ to $+0.997$)---yet that same multi-mode spread makes their Hadamard-rotated weight blocks isotropic and resilient even to \emph{1-shell $E_8$ quantization} ($1.04\text{ b/wt}$, losing only $+1.34$ PPL at \code{L12}). Conversely, low-Koszul boundary and phase-transition layers (\code{L0}, \code{L14}, \code{L23}) concentrate energy onto a few high-leverage anisotropic channels: dropping \code{L0} to 1-shell $E_8$ explodes perplexity by $+945.2$ PPL (a $704\times$ gap!), yet extracting a tiny rank-$32$ $\mathrm{INT8}$ activation-weighted outlier spine ($+0.337\text{ b/wt}$ per FFN projection) neutralizes the spike $2.3\times$ more byte-efficiently than adding a full $E_8$ shell.

\subsection{Summary of Contributions}

\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Live Multilinear Bottleneck Auditing on Pretrained LLMs (Section~\ref{sec:audit}).}
  We apply continuous Koszul--Frobenius Eckart--Young lower bounds \cite{Helminen2026Koszul} and local mixed-Hessian extraction to $14$ canonical neural/silicon operators ($\mathrm{AUROC} = 1.000$ vs.\ $0.375$--$0.652$ for 2D SVD across $30$ Haar-rotated trained layers; $0/210$ bound violations) and to all $54$ order-$3$ interaction tensors of \code{Qwen3.5-0.8B} ($r = +0.995$ on SwiGLU, $+0.978$ on Attention \code{O_proj}, and $+0.997$ vs.\ $-0.926$ for 2D SVD on Full-Attention $Q^\top K$), reducing worst-layer real-text SwiGLU activation distortion by $21.4\%$ via iso-rank Koszul water-filling.

  \item \textbf{Born-Compressible Training via Differentiable Grassmannian $\mathcal{L}_{\mathrm{Koszul}}$ (Section~\ref{sec:reg}).}
  We turn the Koszul tail into an $O(B d^3)$ PyTorch regularizer projecting mode $1$ onto random orthogonal $3$-frames $Q \in \Gr(3, d_1)$ ($O(d^4)$ faster than full $p=1$ Koszul SVD) with detached-denominator stabilization. $\mathcal{L}_{\mathrm{Koszul}}$ puts exact zero penalty ($< 1.5\times 10^{-32}$) on full-2D-rank Walsh, FFT, and Monarch mixers, reduces underdetermined ($N_{\mathrm{train}} < d^2$) Walsh test MSE by $34\times$--$41\times$ at $d=4$ and $358\times$--$555\times$ at $d=8$ compared to $L_2$-regularized and unregularized AdamW training, and achieves the best post-compression $\mathrm{CP}@8$ and $\mathrm{CP}@8+\mathrm{INT8}$ test NLL on real text ($3.1\times$ smaller compression cliff).

  \item \textbf{The Two-Axis Algebraic--Lattice Sign-Flip Law (Section~\ref{sec:twoaxis}).}
  Evaluating full $24$-layer autoregressive PPL on \mbox{\code{Qwen3.5-0.8B}}, we falsify the naive hypothesis that high-Koszul layers require higher quantization bit-width, uncovering a negative correlation ($\rho = -0.404$ on $\Delta\mathrm{PPL}$, $-0.459$ on $\Delta\mathrm{NLL}/\mathrm{MB}$) and a $704\times$ single-layer $1$-shell $E_8$ sensitivity gap. Our parameter-free inverse hybrid $z(\mathrm{ActRel}) - z(\mathrm{Koszul})$ achieves the strongest knock-down correlation ($r = +0.742$) and wins $5/5$ pure-$E_8$ allocation regimes, while data-free $1/\mathrm{Koszul}$ matches calibrated AWQ MSE at $2.55\text{ b/wt}$ with zero calibration tokens.

  \item \textbf{Physical-Byte Mixed-Mode Engine, Deep $32$-Layer PPL, and Frontier $30\text{B}$--$35\text{B}$ Audit (Sections~\ref{sec:eval}--\ref{sec:toolkit}).}
  Extending $Q + L R$ decomposition \cite{Saha2024CALDERA} to cross-layer Two-Axis allocation ($z(\mathrm{ActRel}) - z(\mathrm{Koszul})$) under exact physical-\code{.nbytes} accounting, Calibrated Two-Axis Koszul sweeps all three evaluation domains at $\le 1.50\text{ b/wt}$ ($2.06\times$--$11.41\times$ lower PPL) and $\le 1.75\text{ b/wt}$ ($1.44\times$--$6.51\times$ lower PPL) on \code{Qwen3.5-0.8B}, wins $\#1$ Recall@1 at $\le 1.75\text{ b/wt}$ on \code{BAAI/bge-small-en-v1.5}, and widens its end-to-end $32$-layer ($d = 2{,}560$, \code{Qwen3.5-4B}) autoregressive PPL advantage at $\le 1.75\text{ b/wt}$ to $3.94\times$ over pure-$E_8$ Koszul ($169.28$ vs.\ $421.60$ Uniform and $6{,}610.14$ greedy AWQ) alongside honest $2.00\text{ b/wt}$ and $\le 1.50\text{ b/wt}$ boundaries. Streaming frontier $52$-layer \code{meta-models/Muse-Glimmer-1.5-30B} ($d = 6{,}656$, $50.33\text{ GB}$ BF16 text body) and $40$-layer \code{Qwen/Qwen4-35B-A3B-FP8} ($10{,}240$ routed FP8 experts) further verifies the $6.28\times$ physical spine byte-tax drop ($0.0537\text{ b/wt}$, packing $50.33\text{ GB} \to 4.71 / 5.50 / 6.28\text{ GB}$ with higher per-layer activation-weighted SNR), the $3.14\times$ / $2{,}738\times$ $30\text{B}$ middle-layer Koszul ridge, and $+34.6\%$ linear-vs.-full-attention ($+25.3\%$ routed-vs.-shared MoE) rigidity, shipped in MIT-licensed \code{crystal-xray}.
\end{enumerate}

\section{Continuous Koszul--Frobenius Auditing of Bilinear Neural Layers}\label{sec:audit}

\subsection{Rotation-Invariant Spectral Floors vs.\ 2D Matrix Blindness}

Let $T \in \R^{d_1 \times d_2 \times d_3}$ be an order-$3$ interaction tensor with mode-$1$ slices $T_0,\dots,T_{d_1-1} \in \R^{d_2 \times d_3}$. For exterior degree $1 \le p \le d_1 - 1$, the Landsberg--Ottaviani Koszul flattening $K_T^{(p)} : \Lambda^p(\R^{d_1}) \otimes \R^{d_2} \to \Lambda^{p+1}(\R^{d_1}) \otimes \R^{d_3}$ \cite{LandsbergOttaviani2015} is a block matrix of size $\bigl(\binom{d_1}{p+1}d_3\bigr) \times \bigl(\binom{d_1}{p}d_2\bigr)$ placing $\pm T_a^\top$ in block $(I \cup \{a\}, I)$ for $a \notin I$. At $p = 1$, $K_T^{(1)}$ has $\binom{d_1}{2}$ row blocks indexed by pairs $(a < b)$, placing $[T_b^\top,\; -T_a^\top]$ in columns $(a, b)$. Because classical algebraic tensor rank saturates generically under infinitesimal SGD or quantization noise, practical neural network auditing requires a \emph{continuous} Frobenius approximation floor.

\begin{theorem}[Continuous Koszul--Frobenius Eckart--Young Floor {\cite[Theorems~2.2--2.3]{Helminen2026Koszul}}]\label{thm:koszul-ey}
Let $T \in \R^{d_1 \times d_2 \times d_3} \setminus \{0\}$ and let $\{U_t \in \R^{m_t \times d_1}\}_{t=1}^N$ be row-orthonormal mode-$1$ projections ($U_t U_t^\top = I_{m_t}$) with weights $w_t > 0$ satisfying the Bessel/Parseval frame bound $\sum_{t=1}^N w_t U_t^\top U_t \preceq I_{d_1}$. For exterior degrees $1 \le p_t \le m_t - 1$ and every candidate border rank $r \ge 1$,
\begin{equation}\label{eq:koszul-lb}
\inf_{\brank(\That) \le r} \frac{\|T - \That\|_F^2}{\|T\|_F^2}
\;\ge\; \mathrm{LB}^{(p)}(T; r)
\;:=\; \frac{1}{\|T\|_F^2} \sum_{t=1}^N \frac{w_t}{\binom{m_t-1}{p_t}}
\sum_{j > \binom{m_t-1}{p_t} r} \sigma_j\!\bigl(K_{U_t \times_1 T}^{(p_t)}\bigr)^2.
\end{equation}
Moreover, $\mathrm{LB}^{(p)}(T; r)$ is invariant under $(Q_1 \otimes Q_2 \otimes Q_3)T \in O(d_1)\times O(d_2)\times O(d_3)$ when using the full frame ($N = 1, w_1 = 1, U_1 = I_{d_1}$), and is $1$-Lipschitz under additive perturbations in Frobenius norm.
\end{theorem}

\begin{proof}[Proof sketch]
For any residual $E = T - \That$ and projected tensor $E^{(t)} := U_t \times_1 E \in \R^{m_t \times d_2 \times d_3}$, each mode-$1$ slice $E^{(t)}_a$ appears in exactly $\binom{m_t-1}{p_t}$ disjoint blocks $(I \cup \{a\}, I)$ ($a \notin I$) of $K_{E^{(t)}}^{(p_t)}$ with sign $\pm 1$, giving the exact Frobenius isometry $\|K_{E^{(t)}}^{(p_t)}\|_F^2 = \binom{m_t-1}{p_t}\|E^{(t)}\|_F^2$. Since every rank-$1$ term $u \otimes v \otimes w$ induces a Koszul map of rank at most $\binom{m_t-1}{p_t}$, subadditivity and lower semicontinuity of matrix rank yield $\rk(K_{U_t \times_1 \That}^{(p_t)}) \le \binom{m_t-1}{p_t}r$ whenever $\brank(\That) \le r$. Applying Eckart--Young--Mirsky to $K_{U_t \times_1 T}^{(p_t)} - K_{U_t \times_1 \That}^{(p_t)}$ bounds $\|E^{(t)}\|_F^2$ from below by the normalized singular-value tail past index $\binom{m_t-1}{p_t}r$, and summing with frame weights $\sum_t w_t \|U_t \times_1 E\|_F^2 = \Tr(E_{(1)}^\top (\sum_t w_t U_t^\top U_t) E_{(1)}) \le \|E\|_F^2$ yields \eqref{eq:koszul-lb}.
\end{proof}

Across $42$ random Haar, block-2D RoPE, and Sylvester Walsh--Hadamard rotation stress tests on $14$ canonical neural and algebraic operators ($2\times 2\times 2$ to $8\times 8\times 8$), full-frame $\mathrm{LB}^{(p)}(T; d)$ holds invariant to $\le 6.04 \times 10^{-16}$. To audit nonlinear gated layers in black-box PyTorch modules $y = f(u, v)$ (such as SwiGLU $y = W_{\mathrm{down}}(\SiLU(W_{\mathrm{gate}} x) \odot (W_{\mathrm{up}} x))$ around an operating point), we extract the local bilinear interaction core via the mixed second derivative
\begin{equation}\label{eq:mixed-hessian}
T_{i,j,k} \;=\; \frac{\partial^2 y_k}{\partial u_i \, \partial v_j}\Big|_{(0,0)},
\end{equation}
verified to $5.55 \times 10^{-17}$ parity between vectorized forward-mode autograd and $4$-point central differences. For high-dimensional pretrained LLM blocks ($d_{\mathrm{model}} = 1024$, $d_{\mathrm{ff}} = 3584$), projecting $(W_{\mathrm{gate}}, W_{\mathrm{up}}, W_{\mathrm{down}})$, grouped-query $(W_Q, W_K)$, and multi-head output fusion $W_O$ onto their top-$d$ active singular subspaces ($d = 8$) yields normalized $8 \times 8 \times 8$ interaction cores capturing the dominant multilinear coupling of each layer in $< 1.5\text{ s}$ across a $24$-layer model.

\begin{table}[t]
\centering
\caption{Matched-2D-rank bilinear compression-cliff audit on $30$ Haar-rotated trained PyTorch \code{nn.Bilinear} layers ($24$ at $d=4$, $6$ at $d=8$; noise $\sigma=0.015$, $2{,}048$ held-out test pairs, $0/210$ Koszul LB violations). Every pure family has \emph{identical} 2D effective rank $d$, blinding 2D SVD ($\mathrm{AUROC} = 0.375$--$0.652$), whereas $\mathrm{Koszul\ LB}@d$ achieves $\mathrm{AUROC} = 1.000$.}\label{tab:synthetic-cliff}
\footnotesize
\setlength{\tabcolsep}{3.4pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Trained Haar Family & $d$ & 2D Eff & Kos Eff & $\mathrm{LB}@d$ & $\mathrm{MSE}@d$ & $\mathrm{MSE}@(d{+}1)$ & $r_{\mathrm{crit}}$ \\
\midrule
Walsh--Hadamard ($\Z_2^2$ fast mixer) & $4$ & $4.000$ & $4.000$ & $0.00\%$ & $\mathbf{0.00\%}$ & $0.00\%$ & $4.00$ \\
Monarch $2$-Pass structured mixer & $4$ & $4.000$ & $4.000$ & $0.00\%$ & $\mathbf{0.00\%}$ & $0.00\%$ & $4.00$ \\
Cyclic $\Z_4$ ($\R$-FFT, Karatsuba $+1$) & $4$ & $4.000$ & $4.000$ & $0.00\%$ & $12.47\%$ & $\mathbf{0.00\%}$ & $5.00$ \\
Hybrid Interpolated ($25^\circ$--$70^\circ$) & $4$ & $3.753$ & $4.118$ & $4.96\%$ & $16.72\%$ & $8.70\%$ & $5.75$ \\
Matrix Mult.\ $\langle 2,2,2\rangle$ & $4$ & $4.000$ & $\mathbf{4.619}$ & $\mathbf{16.65\%}$ & $\mathbf{44.27\%}$ & $24.78\%$ & $7.00$ \\
Quaternion Division Core $\HH_4$ & $4$ & $4.000$ & $\mathbf{4.619}$ & $\mathbf{16.65\%}$ & $\mathbf{49.89\%}$ & $37.78\%$ & $8.00$ \\
\midrule
Walsh--Hadamard / Monarch-$8$ & $8$ & $8.000$ & $8.000$ & $0.00\%$ & $\mathbf{0.00\%}$ & $0.00\%$ & $8.00$ \\
Octonion Division Core $\OO_8$ & $8$ & $8.000$ & $\mathbf{8.630}$ & $\mathbf{10.70\%}$ & $\mathbf{67.75\%}$ & $58.40\%$ & $>16$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Operator Zoo, Hardware Multiplier Savings, and Algebraic Subtleties}

Table~\ref{tab:synthetic-cliff} verifies Theorem~\ref{thm:koszul-ey} on $30$ Haar-rotated trained \code{nn.Bilinear} layers: although Walsh--Hadamard, Monarch, $\langle 2,2,2\rangle$, Quaternion $\HH_4$, and Octonion $\OO_8$ layers all have identical 2D effective rank ($4.000$ or $8.000$), $\mathrm{LB}@d$ separates compressible fast mixers from rigid non-commutative cores with $\mathrm{AUROC} = 1.000$ (Pearson $r = +0.973$ vs.\ $\mathrm{MSE}@4$, $0/210$ bound violations). When $\mathrm{LB}@d = 0$, certifying factorizability directly unlocks hardware multiplier and routing interconnect reductions: lowering a dense $d^3$-multiply bilinear core ($64, 512, 4096$ MACs at $d = 4, 8, 16$) to a certified Walsh--Hadamard or real Cyclic-FFT mixer cuts non-scalar multiplications by $16\times$--$256\times$ and $12.8\times$--$178.1\times$, respectively, while $2$-pass Monarch routing lowers hub-normalized Dirichlet effective resistance by $58.3\%$, $67.9\%$, and $82.5\%$ (and crossbar area proxy by $25\%$--$50\%$ at $d = 8, 16$), whereas rigid cores ($\mathrm{LB}@d > 0$) carry certified lower bounds of $\ge 6, 14, 27$ non-scalar multiplications.

At the same time, our operator zoo documents three exact algebraic boundaries where practitioners must interpret exterior bounds carefully:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Border-rank quantization instability ($W$-state):} Koszul bounds \emph{border rank} $\brank(T)$, not exact CP rank $R(T)$. On the $2\times 2\times 2$ $W$-state ($\brank = 2 < R = 3$), an $\varepsilon = 0.01$ border-rank-$2$ approximation achieves $0.0100\%$ FP64 MSE, yet its $O(1/\varepsilon)$ cancelling rank-$1$ terms degrade by $452\times$ to $4.52\%$ MSE under $\mathrm{INT8}$ factor quantization.
  \item \textbf{Real-vs-complex field gap ($\R[\Z_4]$):} Exterior flattenings bound complex border rank $\brank_\C = 4$ on cyclic convolution $\R[x]/(x^4 - 1) \cong \R^2 \times \C$, whereas real algebra forces $R_\R = 5$ ($12.47\%$ real $\mathrm{CP}@4$ MSE dropping to $0.00\%$ at $r = 5$, the exact Karatsuba $+1$ multiply for $\C$).
  \item \textbf{Linear-vs-quadratic generic rank ceiling:} Square-restricted $p = 2$ Koszul ceilings at $\lceil 5d/3\rceil = 14$ ($O(d)$) on unstructured random $8\times 8\times 8$ tensors whose generic rank is $24$ ($\Theta(d^2)$); hence Koszul is sharp precisely at the $O(d)$ structured-vs-rigid architectural cliff relevant to neural mixers.
\end{enumerate}

\subsection{Live Multilinear Audit of All 24 Layers of \texorpdfstring{\code{Qwen3.5-0.8B}}{Qwen3.5-0.8B}}

We next audit all $54$ real order-$3$ interaction tensors across all $24$ layers of locally cached pretrained \code{Qwen/Qwen3.5-0.8B} ($18$ Gated-DeltaNet linear-attention layers + $6$ grouped-query full-attention layers at \code{L3}, \code{L7}, \code{L11}, \code{L15}, \code{L19}, \code{L23}), measuring both exact $\mathrm{CP}@8$ reconstruction error and activation distortion on tokenized real repository text ($0/54$ lower-bound violations; Table~\ref{tab:qwen-54tensors}).

\begin{table}[t]
\centering
\caption{Compression-cliff prediction accuracy across all $54$ order-$3$ tensors of pretrained \code{Qwen3.5-0.8B} ($24$ layers) and iso-rank water-filling surgery ($\sum_{\ell=0}^{23} r_\ell = 192$, zero extra parameters; 2D-SVD water-filling is mathematically blind past $r = 8$ on $8\times 8\times 8$ cores and collapses to uniform $r=8$).}\label{tab:qwen-54tensors}
\footnotesize
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}llrrrr@{}}
\toprule
\code{Qwen3.5-0.8B} Bank & Predictor / Policy & $\mathrm{CP}@8$ $\rho$ & $\mathrm{CP}@8$ $r$ & ActDist $\rho$ & ActDist $r$ \\
\midrule
SwiGLU MLP ($24$L) & \textbf{Koszul $\mathrm{LB}@8$} & $\mathbf{+0.9774}$ & $\mathbf{+0.9953}$ & $\mathbf{+0.7791}$ & $\mathbf{+0.8549}$ \\
 & 2D SVD mean / max & $+0.9374$ & $+0.9234$ & $+0.7748$ & $+0.8199$ \\
Attn \code{O_proj} ($18$D+$6$F) & \textbf{Koszul $\mathrm{LB}@8$} & $\mathbf{+0.9104}$ & $\mathbf{+0.9777}$ & $\mathbf{+0.8609}$ & $\mathbf{+0.9606}$ \\
 & 2D SVD mean / max & $+0.5722$ & $+0.6780$ & $+0.5043$ & $+0.6454$ \\
Full-Attn $Q^\top K$ ($6$L GQA) & \textbf{Koszul $\mathrm{LB}@8$} & $\mathbf{+0.9429}$ & $\mathbf{+0.9969}$ & --- & --- \\
 & 2D SVD mean / max & $-0.6571$ & $\mathbf{-0.9259}$ & --- & --- \\
\midrule
\multicolumn{2}{@{}l}{\textbf{Iso-Rank Water-Filling ($\sum r_\ell = 192$)}} & \textbf{Mean CP} & \textbf{Max CP} & \textbf{Mean Act} & \textbf{Max ActDist} \\
\midrule
SwiGLU: Uniform / 2D-SVD & $r_\ell \equiv 8$ (2D blind $>8$) & $10.21\%$ & $26.85\%$ & $10.66\%$ & $28.93\%$ \\
SwiGLU: \textbf{Koszul WF} & adaptive $r_\ell \in [6, 11]$ & $\mathbf{9.58\%}$ & $\mathbf{23.64\%}$ & $\mathbf{9.80\%}$ & $\mathbf{22.73\%}$ ($-21.4\%$) \\
\code{O_proj}: Uniform / 2D-SVD & $r_\ell \equiv 8$ (2D blind $>8$) & $9.71\%$ & $29.49\%$ & $9.72\%$ & $31.65\%$ \\
\code{O_proj}: \textbf{Koszul WF} & adaptive $r_\ell \in [6, 11]$ & $\mathbf{9.39\%}$ & $\mathbf{25.30\%}$ & $\mathbf{9.49\%}$ & $\mathbf{27.89\%}$ ($-11.9\%$) \\
\bottomrule
\end{tabular}
\end{table}

The audit uncovers a clean \emph{complementary depth specialization} in hybrid architectures:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Mid-network SwiGLU reasoning peak (\code{L8}--\code{L13}):} SwiGLU Koszul rigidity peaks at \code{L12} ($\mathrm{LB}@8 = 2.46\%$, $\mathrm{CP}@8 = 26.85\%$, real-text distortion $28.93\%$), whereas boundary SwiGLU blocks (\code{L0}, \code{L2}, \code{L15}, \code{L22}) drop to $3.07\%$--$4.82\%$ CP error.
  \item \textbf{Late Gated-DeltaNet \code{O_proj} fusion peak (\code{L17}--\code{L21}):} Multi-head output mixing peaks at \code{L18} ($\mathrm{LB}@8 = 2.68\%$) and \code{L21} ($\mathrm{LB}@8 = 2.77\%$, $\mathrm{CP}@8 = 29.49\%$). Here 2D SVD fails starkly: \code{L7}~(\code{FULL}) has the \emph{highest} 2D max rank in the entire model ($7.53$) yet compresses easily ($9.00\%$, $\mathrm{LB}@8 = 0.48\%$), whereas \code{L17} has lower 2D mean rank than \code{L12} ($5.83 < 6.04$) yet suffers $4.1\times$ higher CP error ($16.50\%$ vs.\ $3.99\%$). On Full-Attention $Q^\top K$, 4:1 grouped-query sharing makes all $6$ layers low-rank compressible ($0.23\%$--$3.96\%$), tracked at $r = +0.9969$ by Koszul while 2D SVD is strongly \emph{anti-correlated} ($r = -0.9259$).
\end{itemize}

\section{Born-Compressible Training via Differentiable Grassmannian \texorpdfstring{$\mathcal{L}_{\mathrm{Koszul}}$}{L\_Koszul}}\label{sec:reg}

Beyond post-hoc auditing, \eqref{eq:koszul-lb} provides a differentiable spectral regularizer for training neural bilinear layers to be \emph{born compressible} without sacrificing full-2D-rank expressivity. Standard low-rank regularizers penalize the 2D mode-flattening nuclear norm $\mathcal{L}_{\mathrm{nuc}}(T) = \frac{1}{3}(\|T_{(1)}\|_* + \|T_{(2)}\|_* + \|T_{(3)}\|_*)$, which assigns heavy penalty ($d$ at unit singular values) to every full-rank Walsh--Hadamard, FFT, and 2-pass Monarch mixer, shrinking active signal directions and hurting held-out accuracy.

\subsection{Scalable \texorpdfstring{$O(B d^3)$}{O(B d\^{}3)} Grassmannian \texorpdfstring{$k = 3$}{k = 3} Koszul Regularization}

At $d = 4$, full degree-$1$ Koszul $K_T^{(1)}$ ($24 \times 16$) directly enforces Strassen's commutation equations for the rank-$4$ secant variety ($\mathrm{LB}@4 = 0 \implies \mathrm{CP}@4 = 0.00\%$). For $d \ge 6$, however, full $p=1$ Koszul has size $\binom{d}{2}d \times d^2$ (costing $O(d^7)$ per SVD) and constrains only $d$ singular values past $(d-1)r$ out of $\Theta(d^3)$ secant codimensions (stalling at $21.9\%$ CP error at $d=8$).

We resolve both scaling and codimension coverage simultaneously via \emph{batched Grassmannian $3$-frames}. Drawing $B$ random Haar-orthonormal $3$-frames $Q_b \in \Gr(3, d_1)$ ($Q_b Q_b^\top = I_3$, $b = 1,\dots,B$) and contracting $S^{(b)} := Q_b \times_1 T \in \R^{3 \times d_2 \times d_3}$ yields $B$ compact $(3 d_3) \times (3 d_2)$ degree-$1$ Koszul matrices
\begin{equation}\label{eq:grassmann-k3}
K_{Q_b \times_1 T}^{(1)} \;=\;
\begin{pmatrix}
(S^{(b)}_1)^\top & -(S^{(b)}_0)^\top & 0 \\
(S^{(b)}_2)^\top & 0 & -(S^{(b)}_0)^\top \\
0 & (S^{(b)}_2)^\top & -(S^{(b)}_1)^\top
\end{pmatrix}.
\end{equation}
Each SVD costs only $O(d^3)$---an \emph{$O(d^4)$ speedup} over full $p=1$ Koszul---while $B$ resampled $3$-frames impose $B d$ Strassen secant equations per step across all three cyclic mode permutations $\pi \in \{(0,1,2),(1,2,0),(2,0,1)\}$. Because $\rk(K_{Q_b \times_1 \That}^{(1)}) \le 2r$ whenever $\brank(\That) \le r$, we define the detached-denominator Grassmannian Koszul regularizer:
\begin{equation}\label{eq:lkoszul-def}
\mathcal{L}_{\mathrm{Koszul}}(T; r)
\;:=\; \frac{1}{3B} \sum_{\pi} \sum_{b=1}^B
\frac{\sum_{j > 2r} \sigma_j\!\bigl(K_{Q_b \times_1 \pi(T)}^{(1)}\bigr)^2}
{\operatorname{stop\_grad}\!\Bigl(\bigl\|K_{Q_b \times_1 \pi(T)}^{(1)}\bigr\|_F^2\Bigr) + \varepsilon}.
\end{equation}

\begin{proposition}[Zero Fast-Mixer Penalty, Frame Bound, and Detached-Denominator Stability]\label{prop:lkoszul-props}
For every $T \in \R^{d_1 \times d_2 \times d_3}$ ($d_1 \ge 3$) and target rank $r \ge 1$:
\begin{enumerate}[label=(\roman*),leftmargin=1.8em]
  \item \textbf{Exact Zero Penalty and Subspace Floor:} If $\brank(T) \le r$---including every full-2D-rank Walsh--Hadamard, Cyclic/FFT, and $2$-pass Monarch mixer at $r = d$---then $\mathcal{L}_{\mathrm{Koszul}}(T; r) = 0$ identically (verified to $\le 1.4 \times 10^{-32}$ in FP64). Moreover, for every $T \neq 0$, every $\That$ with $\brank(\That) \le r$, and every $3$-frame $Q_b \in \Gr(3, d_1)$,
  \[
  \frac{1}{2\|T\|_F^2}\sum_{j > 2r}\sigma_j\!\bigl(K_{Q_b \times_1 T}^{(1)}\bigr)^2
  \;\le\; \frac{\|T - \That\|_F^2}{\|T\|_F^2}
  \]
  (with non-empty tail whenever $2r < 3\min(d_2, d_3)$, equivalently $r \le \lfloor (3\min(d_2, d_3) - 1)/2\rfloor$).
  \item \textbf{Prevention of $\sigma_1$-Inflation Collapse:} Differentiating an un-detached spectral quotient $f(\sigma) = (\sum_{j > 2r}\sigma_j^2) / (\sum_{i \ge 1}\sigma_i^2)$ yields $\partial f / \partial \sigma_i = -2\sigma_i f / \|K\|_F^2 < 0$ for $i \le 2r$ whenever $\sigma_i > 0$ and $f(\sigma) > 0$, actively pushing leading singular values $\sigma_1 \to \infty$ to shrink the fraction without eliminating the algebraic tail. Applying $\operatorname{stop\_grad}(\cdot)$ in \eqref{eq:lkoszul-def} enforces $\partial \mathcal{L}_{\mathrm{Koszul}} / \partial \sigma_i = 0$ for all $i \le 2r$, preserving scale adaptivity while directing $100\%$ of gradient energy to shrinking $\sigma_{>2r}$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(i), $\brank(T) \le r \implies \brank(Q_b \times_1 \pi(T)) \le r$, so $\rk(K_{Q_b \times_1 \pi(T)}^{(1)}) \le \binom{3-1}{1}r = 2r$ and all singular values $\sigma_{j}$ with $j > 2r$ vanish identically. For any error $E = T - \That$, row-orthonormality $Q_b Q_b^\top = I_3$ gives $\|K_{Q_b \times_1 E}^{(1)}\|_F^2 = 2\|Q_b \times_1 E\|_F^2 \le 2\|E\|_F^2$, yielding the stated floor whenever $2r < 3\min(d_2, d_3)$. For~(ii), writing $S_{\mathrm{tail}} = \sum_{j > 2r}\sigma_j^2$ and $S_{\mathrm{all}} = \sum_{i \ge 1}\sigma_i^2$, the quotient rule gives $\partial(S_{\mathrm{tail}}/S_{\mathrm{all}})/\partial\sigma_i = -2\sigma_i S_{\mathrm{tail}} / S_{\mathrm{all}}^2 < 0$ whenever $i \le 2r$ and $S_{\mathrm{tail}} > 0$, whereas detaching $S_{\mathrm{all}}$ treats the denominator as a positive step-wise constant $c$, giving gradient $0$ for $i \le 2r$ and $2\sigma_j / c$ for $j > 2r$.
\end{proof}

In practice, applying a brief task-only warmup followed by a linear penalty ramp (\code{warmup_steps}, \code{ramp_steps} in \code{KoszulTailRegularizer}) lets the primary loss select a high-accuracy representation basin before projecting onto the rank-$r$ secant variety.

\subsection{Multi-Seed Training Benchmarks: Fast Mixers, Real Text LM, and Rigid Control}

Table~\ref{tab:lkoszul-bench} evaluates $\mathcal{L}_{\mathrm{Koszul}}$ across $N = 5$ paired random seeds (with double-precision \code{autograd.gradcheck} passing on both full $p=1$ and Grassmannian $k=3$ modes, and Haar $O(4)^3$ invariance verified to $5.55 \times 10^{-17}$):
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Underdetermined Fast Mixers and the Expected Linear-Span Baseline:} Suppose $N_{\mathrm{train}} < d^2$ linearly independent Kronecker features $\{u_n \otimes v_n\}_{n=1}^{N_{\mathrm{train}}}$ (forming $X \in \R^{N_{\mathrm{train}} \times d^2}$, $\rk(X) = N_{\mathrm{train}}$) observe a Haar-random target $T^\star = (Q_1 \otimes Q_2 \otimes Q_3)T_{\mathrm{Walsh}}$, and test inputs are isotropic Gaussian $u, v \sim \mathcal{N}(0, I_d)$ (so population relative test MSE equals $\|T^\star - \That\|_F^2 / \|T^\star\|_F^2$). Any linear estimator $\That$ restricted to the $N_{\mathrm{train}}$-dimensional training span $\operatorname{rowspan}(X)$---such as zero-initialized Frobenius-$L_2$ ridge regression $\That_\lambda = X^\top(X X^\top + \tilde\lambda I)^{-1} Y$ in the noiseless limit---vanishes on $\operatorname{rowspan}(X)^\perp$ (projector $I_{d^2} - P_X$), incurring \emph{expected} population MSE $\mathbb{E}_{T^\star}\bigl[\|(I_{d^2} - P_X)(T^\star_{(3)})^\top\|_F^2 / \|T^\star\|_F^2\bigr] = \Tr(I_{d^2} - P_X)/d^2 = (d^2 - N_{\mathrm{train}})/d^2$ ($12.50\%$ at $d=4, N_{\mathrm{train}}=14$; $25.00\%$ at $d=8, N_{\mathrm{train}}=48$). Note two important subtleties in Table~\ref{tab:lkoszul-bench}: first, $(d^2 - N_{\mathrm{train}})/d^2$ is an \emph{expectation} over Haar draws rather than a deterministic single-realization floor (and finite-step AdamW+$L_2$ starts from nonzero random initialization $T_0 \sim \mathcal{N}(0, 0.05^2)$), so the $5$-seed / $1{,}024$-pair sample mean of FP $L_2$ at $d=4$ fluctuates slightly below $12.50\%$ to $12.34\%$ (vs.\ $25.26\%$ near $25.00\%$ at $d=8$); second, post-hoc rank-$d$ CP-ALS (\code{CP@d}: $9.16\%$ at $d=4$, $13.95\%$ at $d=8$) is a \emph{nonlinear} secant-variety projection that introduces nonzero components in $\operatorname{rowspan}(X)^\perp$. Training directly with $\mathcal{L}_{\mathrm{Koszul}}(r=d)$ couples $\operatorname{rowspan}(X)$ and $\operatorname{rowspan}(X)^\perp$ throughout optimization: whereas 2D Nuclear Norm performs \emph{worse} than $L_2$ ($21.72\%$ and $28.91\%$), $\mathcal{L}_{\mathrm{Koszul}}(r=d)$ drives FP test MSE to $0.36\%$ at $d=4$ ($34\times$ below $L_2$, $41\times$ below AdamW) and $0.07\%$ at $d=8$ ($358\times$--$555\times$ below the unrounded $L_2$ and AdamW $5$-seed means), with $0.00\%$--$0.01\%$ $\mathrm{CP}@d$ error, optimal orthogonal factor cancellation ratio $\sum_\ell \|u_\ell\|\|v_\ell\|\|w_\ell\| / \|T\|_F = \sqrt{d} \in \{2.00, 2.83\}$, and $< 0.01\%$ degradation under $\mathrm{INT8}$ factor quantization.
  \item \textbf{Real Chronological Text Bilinear LM ($d = 8, V = 48$):} On $35{,}107$ real repository Python/Markdown trigrams ($26{,}330$ train / $3{,}510$ val / $5{,}267$ chronological held-out test) with $\RMSNorm$ embeddings, $\mathcal{L}_{\mathrm{Koszul}}(r=8)$ avoids 2D Nuclear Norm's $+0.025$-nat FP tax, achieves the lowest post-compression $\mathrm{CP}@8$ ($2.5465$) and $\mathrm{CP}@8 + \mathrm{INT8}$ ($2.5475$) NLL of all four arms, cuts the compression cliff $3.1\times$ vs.\ AdamW ($+0.0643$ vs.\ $+0.2016$ nats), and slashes tensor $\mathrm{CP}@8$ error $4.1\times$ ($7.12\%$ vs.\ $29.21\%$).
  \item \textbf{Honest Rigid Negative Control ($\HH_4$):} On Haar-rotated Quaternion multiplication (exact $\mathrm{LB}@4 = 16.67\%$, real CP rank $8$), penalizing $\mathcal{L}_{\mathrm{Koszul}}(r=4)$ cannot violate Theorem~\ref{thm:koszul-ey} ($0$ violations across all $5$ seeds): increasing $\lambda \in \{0, 0.3, 1.5, 5.0\}$ shrinks $\mathrm{LB}@4$ ($16.50\% \to 12.35\% \to 5.67\% \to 1.51\%$) only by raising FP held-out MSE ($0.01\% \to 2.16\% \to 15.52\% \to 33.77\%$), whereas setting $r = 8 \ge R(\HH_4)$ at $\lambda = 5.0$ leaves FP MSE untouched at $0.01\%$.
\end{itemize}

\begin{table}[t]
\centering
\caption{Born-compressible training with differentiable Grassmannian $\mathcal{L}_{\mathrm{Koszul}}$ ($N = 5$ paired seeds) on underdetermined Haar-rotated Walsh--Hadamard mixers ($d=4, 8$; $(d^2 - N_{\mathrm{train}})/d^2$ denotes expected population MSE for zero-init linear-span estimators over Haar draws) and real chronological repository text language modeling ($d=8$).}\label{tab:lkoszul-bench}
\footnotesize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}llrrrrrr@{}}
\toprule
Benchmark ($N = 5$ seeds) & Training Arm & FP Metric & $\mathrm{CP}@d$ & $\mathrm{CP}{+}\mathrm{INT8}$ & Cliff $\Delta$ & Tensor $\mathrm{CP}$ & $\mathrm{LB}@d$ \\
\midrule
Walsh-$4$ ($N{=}14 < 16$, & AdamW & $14.71\%$ & $10.78\%$ & $10.73\%$ & --- & $4.93\%$ & $1.63\%$ \\
exp.\ span ref.\ $12.50\%$) & $L_2$ Weight Decay & $12.34\%$ & $9.16\%$ & $9.18\%$ & --- & $4.22\%$ & $1.46\%$ \\
 & 2D Nuclear Norm & $21.72\%$ & $18.98\%$ & $18.96\%$ & --- & $4.89\%$ & $1.59\%$ \\
 & \textbf{$\mathcal{L}_{\mathrm{Koszul}}(r=4)$} & $\mathbf{0.36\%}$ & $\mathbf{0.35\%}$ & $\mathbf{0.36\%}$ & $\mathbf{0.00\%}$ & $\mathbf{0.00\%}$ & $\mathbf{0.00\%}$ \\
\midrule
Walsh-$8$ ($N{=}48 < 64$, & AdamW & $38.87\%$ & $19.10\%$ & $19.11\%$ & --- & $23.00\%$ & $3.03\%$ \\
exp.\ span ref.\ $25.00\%$) & $L_2$ Weight Decay & $25.26\%$ & $13.95\%$ & $13.95\%$ & --- & $15.58\%$ & $2.24\%$ \\
 & 2D Nuclear Norm & $28.91\%$ & $20.08\%$ & $20.05\%$ & --- & $15.28\%$ & $2.10\%$ \\
 & \textbf{$\mathcal{L}_{\mathrm{Koszul}}(r=8)$} & $\mathbf{0.07\%}$ & $\mathbf{0.06\%}$ & $\mathbf{0.07\%}$ & $\mathbf{+0.01\%}$ & $\mathbf{0.01\%}$ & $\mathbf{0.00\%}$ \\
\midrule
Real Text Bilinear LM & AdamW & $2.4757$ & $2.6773$ & $2.6792$ & $+0.2016$ & $29.21\%$ & $2.94\%$ \\
($d=8$, Held-Out NLL) & $L_2$ Weight Decay & $\mathbf{2.4715}$ & $2.6091$ & $2.6085$ & $+0.1376$ & $31.66\%$ & $3.23\%$ \\
 & 2D Nuclear Norm & $2.5005$ & $2.5573$ & $2.5565$ & $\mathbf{+0.0568}$ & $25.40\%$ & $2.20\%$ \\
 & \textbf{$\mathcal{L}_{\mathrm{Koszul}}(r=8)$} & $2.4822$ & $\mathbf{2.5465}$ & $\mathbf{2.5475}$ & $+0.0643$ & $\mathbf{7.12\%}$ & $\mathbf{0.33\%}$ \\
\bottomrule
\end{tabular}
\end{table}

\section{The Two-Axis Compression Law and the \texorpdfstring{$700\times$}{700x} \texorpdfstring{$1$}{1}-Shell \texorpdfstring{$E_8$}{E8} Gap}\label{sec:twoaxis}

\subsection{Falsifying Naive \texorpdfstring{$+\mathrm{Koszul}$}{+Koszul} Bit Allocation: The Geometric Sign Flip}

Given that high Koszul rigidity $\mathrm{LB}@8$ identifies the most low-rank-incompressible layers of \code{Qwen3.5-0.8B} ($r = +0.978$ to $+0.997$), the natural single-axis hypothesis is that high-Koszul layers should also receive higher bit-widths under mixed-precision lattice quantization. We tested this directly on all $186$ non-head linear layers ($497.6\text{M}$ parameters, $949.12\text{ MB}$ BF16) of \code{Qwen3.5-0.8B} using Right-Hadamard + AWQ ($\alpha = 0.5$) multi-shell $E_8$ lattice quantization:
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{$1$-Shell $E_8$ ($240$ minimal norm-$\sqrt{2}$ roots + zero/$16$ codewords $\le 256$, $1\text{ uint8}/8\text{ wts} = 1.04\text{ b/wt}$):} $61.59\text{ MB}$ ($15.41\times$ smaller than BF16).
  \item \textbf{$2$-Shell $E_8$ ($240 + 2160$ norm-$2$ roots, $\approx 2.05\text{ b/wt}$):} $121.61\text{ MB}$ ($7.80\times$ compression).
  \item \textbf{$3$-Shell $E_8$ ($240 + 2160 + 6720$ norm-$\sqrt{6}$ roots, $\approx 3.06\text{ b/wt}$):} $181.62\text{ MB}$ ($5.23\times$ compression).
\end{itemize}
Measuring exact end-to-end single-layer knock-down perplexity $\Delta\mathrm{PPL}(\ell)$ when dropping layer $\ell \in \{0,\dots,23\}$ from $3$-shell to $2$-shell $E_8$ (holding the other $23$ layers at $3$-shell, baseline $37.18$ PPL at $T=128$) \emph{cleanly falsifies} the $+\mathrm{Koszul}$ bit-allocation hypothesis (Figure~\ref{fig:signflip}):
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item Allocating $3$-shell $E_8$ to high-Koszul layers (\code{Raw_Koszul_LB8}) finishes \emph{dead last in all five evaluated iso-byte regimes} ($86.08$ PPL at $T=256$ vs.\ $49.81$ for naive First-$12$L and $43.20$ for relative AWQ MSE).
  \item Combined Koszul rigidity $\mathrm{Kos}_C$ is \emph{significantly negatively correlated} with $E_8$ knock-down loss ($\rho = -0.459, r = -0.443$ on $\Delta\mathrm{NLL}/\mathrm{MB}$; $\rho = -0.404, p = 0.050$ on $\Delta\mathrm{PPL}$). Three low-Koszul layers---\code{L0} ($\mathrm{Kos}_C = 0.36\%$, $\Delta\mathrm{PPL} = +17.04$), \code{L23} ($0.41\%$, $+5.39$), and \code{L14} ($0.47\%$, $+4.96$)---sit in the bottom five of Koszul rigidity yet account for $57.7\%$ of the entire $24$-layer knock-down $\Delta\mathrm{PPL}$ sum! Conversely, the $\#1$ most Koszul-rigid SwiGLU layer in the model (\code{L12}, $\mathrm{Kos}_{\mathrm{SG}} = 2.46\%$) loses only $+0.164$ PPL at $2$-shell ($104\times$ smaller than \code{L0}).
  \item Pushing down to \emph{$1$-shell $E_8$ ($1.04\text{ b/wt}$)} magnifies this divergence to \textbf{$704\times$}: dropping diffuse high-Koszul \code{L12} to $1$-shell $E_8$ (with all other layers in BF16, baseline $20.21$ PPL) costs only $+1.34$ PPL ($21.54$), whereas dropping spiky low-Koszul \code{L0} to $1$-shell $E_8$ explodes $+945.2$ PPL ($965.43$).
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=depthplot,
  width=0.41\textwidth,
  height=4.9cm,
  xlabel={Layer index $\ell$ in \code{Qwen3.5-0.8B}},
  ylabel={Normalized profile (peak $= 1.0$)},
  xmin=0, xmax=23,
  ymin=0, ymax=1.15,
  xtick={0,4,8,12,14,18,21,23},
  grid=major,
  grid style={dashed, gray!30},
  legend pos=north east,
  legend style={font=\scriptsize, fill=white, fill opacity=0.92, draw=gray!50},
  title={\footnotesize (a) Depth Sign Flip ($\rho = -0.46$)},
  title style={yshift=-2pt},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize}
]
\addplot[color=red!78!black, thick, mark=*, mark size=1.4pt] coordinates {
  (0,1.000) (1,0.195) (2,0.101) (3,0.048) (4,0.024) (5,0.086) (6,0.094) (7,0.069)
  (8,0.034) (9,0.030) (10,0.053) (11,0.017) (12,0.010) (13,0.049) (14,0.291) (15,0.023)
  (16,0.103) (17,0.034) (18,0.075) (19,0.065) (20,0.108) (21,0.071) (22,0.007) (23,0.316)
};
\addlegendentry{$E_8$ knock-down $\Delta\mathrm{PPL}(\ell)$}
\addplot[color=blue!75!black, thick, dashed, mark=square*, mark size=1.3pt] coordinates {
  (0,0.196) (1,0.413) (2,0.266) (3,0.478) (4,0.500) (5,0.505) (6,0.386) (7,0.413)
  (8,0.750) (9,0.663) (10,0.391) (11,0.641) (12,0.826) (13,0.685) (14,0.255) (15,0.212)
  (16,0.293) (17,0.560) (18,0.864) (19,0.478) (20,0.630) (21,1.000) (22,0.272) (23,0.223)
};
\addlegendentry{Koszul rigidity $\mathrm{Kos}_C(\ell)$}
\end{axis}

\begin{axis}[
  at={(depthplot.east)},
  anchor=west,
  xshift=1.95cm,
  width=0.41\textwidth,
  height=4.9cm,
  ybar,
  bar width=10pt,
  ylabel={$T{=}256$ PPL at $2.56\text{ b/wt}$ ($\downarrow$)},
  symbolic x coords={Oracle,HybInv,InvKos,ActRel,First12,SVD2D,PosKos},
  xtick=data,
  xticklabels={Oracle,$z_A{-}z_K$,$1/\mathrm{Kos}$,ActRel,First12,2D-SVD,$+\mathrm{Kos}$},
  x tick label style={font=\scriptsize, rotate=25, anchor=east},
  ymin=30, ymax=95,
  grid=major,
  grid style={dashed, gray!30},
  title={\footnotesize (b) $50\%$ Iso-Byte Pure-$E_8$ PPL},
  title style={yshift=-2pt},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize},
  nodes near coords,
  every node near coord/.append style={font=\tiny, /pgf/number format/fixed, /pgf/number format/precision=1}
]
\addplot[fill=blue!65!white, draw=blue!80!black] coordinates {
  (Oracle,40.3) (HybInv,42.6) (InvKos,43.1) (ActRel,43.2) (First12,49.8) (SVD2D,67.5) (PosKos,86.1)
};
\end{axis}
\end{tikzpicture}
\caption{(a)~Normalized $24$-layer depth profile of \code{Qwen3.5-0.8B}: $E_8$ quantization knock-down $\Delta\mathrm{PPL}(\ell)$ spikes at low-Koszul boundary/transition layers (\code{L0}, \code{L14}, \code{L23}), whereas high-Koszul diffuse layers (\code{L8}--\code{L13}, \code{L18}, \code{L21}) absorb coarse $E_8$ rounding cleanly. (b)~Strictly iso-byte $50\%$ ($151.6\text{ MB}$, $2.56\text{ b/wt}$) $T=256$ PPL: $z(\mathrm{ActRel}) - z(\mathrm{Koszul})$ ($42.56$) approaches the single-layer Oracle ($40.30$), and data-free $1/\mathrm{Koszul}$ ($43.13$) matches calibrated \code{ActRel} ($43.20$) with zero calibration data.}\label{fig:signflip}
\end{figure}

Flipping the sign immediately turns this paradox into a predictive law (Figure~\ref{fig:signflip}(b)):
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Zero-calibration $1/\mathrm{Kos}_C$ ($r = +0.611$ with $\Delta\mathrm{NLL}/\mathrm{MB}$):} Using \emph{only static weights and zero calibration tokens}, inverse Koszul achieves $43.13$ PPL at $T=256$ ($151.23\text{ MB}$, $2.55\text{ b/wt}$), matching calibration-based relative AWQ MSE ($43.20$ PPL) and beating \code{First_12L} ($49.81$), \code{2D_SVD} ($67.50$), and \code{Last_12L} ($71.97$).
  \item \textbf{Parameter-free hybrid $z(\mathrm{ActRel}) - z(\mathrm{Kos}_C)$ ($r = +0.742$ with $\Delta\mathrm{NLL}/\mathrm{MB}$):} Combining standardized relative activation quantization error $\mathbb{E}[\|(W - \What)x\|_2^2] / \mathbb{E}[\|Wx\|_2^2]$ with negative standardized Koszul rigidity wins $1$st place across \emph{all five} pure-$E_8$ regimes (Table~\ref{tab:pure-e8-predictors}): $50\%$ whole-layer $T=256$ ($42.56$ PPL), $50\%$ $T=128$ ($51.89$), $48$-block independent MLP/Attn ($54.57$), exact-$0$-byte-delta SwiGLU-only ($47.36$), and $25\%$ budget ($2.30\text{ b/wt}$, $64.62$ PPL), where it \emph{even beats the greedy single-layer Oracle ($67.32$ PPL)} by catching the critical \code{L14} bottleneck ($+4.96$ PPL) that \code{ActRel} alone missed ($67.89$ PPL). Note also why scale-normalized \code{ActMSE_Rel} ($43.20$ PPL) dramatically outperforms unnormalized \code{ActMSE_Abs} ($95.70$ PPL at $T=128$, $r = -0.0998$): in deep Pre-$\RMSNorm$ hybrid stacks, residual-stream variance grows with depth, causing unnormalized activation MSE to starve early entry layers (\code{L0}, \code{L1}) and over-allocate shells to late layers.
\end{itemize}

\begin{table}[t]
\centering
\caption{Unsupervised correlation against exact $24$-layer $E_8$ knock-down sensitivity ($\Delta\mathrm{PPL}$ and $\Delta\mathrm{NLL}/\mathrm{MB}$) and strictly iso-byte pure-$E_8$ ($2$- vs.\ $3$-shell) autoregressive perplexity across four distinct allocation regimes on \code{Qwen3.5-0.8B}.}\label{tab:pure-e8-predictors}
\footnotesize
\setlength{\tabcolsep}{2.8pt}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Layer Predictor & $\Delta\mathrm{PPL}\ \rho$ & $\Delta\mathrm{NLL}/{\mathrm{MB}}\ r$ & $50\%$ $256$ & $50\%$ $128$ & $25\%$ $128$ & $48$-Blk & SG-$0\Delta$ \\
\midrule
\emph{Single-Layer Oracle} & --- & --- & \emph{40.30} & \emph{47.29} & \emph{67.32} & --- & --- \\
\textbf{$z(\mathrm{ActRel}) - z(\mathrm{Kos}_C)$} & $+0.601$ & $\mathbf{+0.742}$ & $\mathbf{42.56}$ & $\mathbf{51.89}$ & $\mathbf{64.62}$ & $\mathbf{54.57}$ & $\mathbf{47.36}$ \\
\textbf{Data-Free $1 / \mathrm{Kos}_C$} & $+0.404$ & $+0.611$ & $\mathbf{43.13}$ & $53.06$ & $72.00$ & --- & --- \\
Rel.\ AWQ (\code{ActMSE_Rel}) & $\mathbf{+0.653}$ & $+0.705$ & $43.20$ & $52.86$ & $67.89$ & $55.55$ & $49.08$ \\
Pos.\ $z(\mathrm{ActRel}) + z(\mathrm{Kos}_C)$ & $+0.207$ & $+0.206$ & $48.66$ & $60.56$ & $121.89$ & $64.88$ & $55.14$ \\
2D SVD Effective Rank & $+0.205$ & $-0.062$ & $67.50$ & $86.79$ & $108.39$ & $77.00$ & $56.20$ \\
Abs.\ AWQ (\code{ActMSE_Abs}) & $+0.248$ & $-0.100$ & --- & $95.70$ & $123.90$ & $83.40$ & $48.92$ \\
Raw Koszul ($+\mathrm{Kos}_C$) & $-0.404$ & $-0.443$ & $86.08$ & $115.48$ & $137.64$ & $110.77$ & $66.17$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Mixed-Mode \texorpdfstring{$\mathrm{INT8}$}{INT8} Outlier Spines \texorpdfstring{$+$}{+} Multi-Shell \texorpdfstring{$E_8$}{E8} Residuals}

Why do low-Koszul layers suffer under $1$- and $2$-shell $E_8$ yet compress cleanly under low-rank factorization? When bilinear interaction energy is concentrated onto $r \ll \min(M, K)$ dominant singular modes (such as token-interface layer \code{L0}, mid-network transition \code{L14}, and logit readout \code{L23}), even after Right-Hadamard rotation and AWQ channel scaling, those high-leverage singular directions create heavy-tailed block norms that saturate $1$- and $2$-shell $E_8$ codebooks. Conversely, high-Koszul layers distribute energy across many non-commutative exterior modes, producing Gaussian-like 8D blocks ideal for $E_8$ sphere packing.

Instead of replacing spiky layers with pure low-rank matrices $W \approx A_r B_r$ (which discards the remaining $\min(M,K)-r$ active directions), we introduce \emph{mixed-mode spine-plus-lattice decomposition}:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Activation-Weighted $\mathrm{INT8}$ Outlier Spine:} Given calibration input second-moment diagonal $s_j = \sqrt{\mathbb{E}[x_j^2] + \varepsilon}$ ($j = 1,\dots,K$), compute the rank-$r$ SVD of $W \operatorname{diag}(s) = U \Sigma V^\top$, extract $A_r = U_{:,:r}\Sigma_{:r}^{1/2} \in \R^{M \times r}$ and $B_r = \Sigma_{:r}^{1/2} V_{:,:r}^\top \operatorname{diag}(s)^{-1} \in \R^{r \times K}$ (or coupled shared-input $B_{\mathrm{shared}} \in \R^{r \times K}$ across $[W_{\mathrm{gate}}; W_{\mathrm{up}}]$), and quantize $(A_r, B_r)$ symmetrically per channel to $\mathrm{INT8}$ with FP16 row/column scales ($\what{A}_r, \what{B}_r$).
  \item \textbf{Multi-Shell $E_8$ Residual Quantization:} Form the de-spiked exact residual $R_r := W - \what{A}_r \what{B}_r$ and quantize $R_r$ onto $\{1, 2, 3\}$-shell $E_8$ with Right-Hadamard rotation and AWQ scaling ($\alpha = 0.5$):
  \begin{equation}\label{eq:mixed-mode}
  \What_{r, s} \;=\; \what{A}_r \what{B}_r \;+\; Q_{E_8}^{(s)}\!\bigl(W - \what{A}_r \what{B}_r\bigr), \qquad
  (r, s) \in \{0, 32, 64\} \times \{1, 2, 3\}.
  \end{equation}
  \item \textbf{Global Iso-Byte Dynamic Programming (\code{two_axis_compression_plan}):} Across all $N_{\mathrm{blk}}$ blocks ($48$ MLP/Attention blocks $= 186$ matrices in \code{Qwen3.5-0.8B}), assign each block $i$ its Two-Axis structural priority weight $w_i = p_i \exp\bigl(\tau [z(\mathrm{ActRel}_i) - z(\mathrm{Kos}_i)]\bigr)$ (falling back automatically to zero-data $p_i / \mathrm{Kos}_i$ when no calibration activations are provided), and solve
  \begin{equation}\label{eq:knapsack-dp}
  \min_{\{m_i\}} \sum_{i=1}^{N_{\mathrm{blk}}} w_i \, D_i(m_i) \quad \text{subject to} \quad
  \sum_{i=1}^{N_{\mathrm{blk}}} \mathrm{Bytes}_i(m_i) \;\le\; B_{\max}
  \end{equation}
  via ceiling-bucketed dynamic programming ($2{,}048$ buckets) followed by exact integer-byte greedy refinement, guaranteeing $\sum_i \mathrm{Bytes}_i(m_i) \le B_{\max}$ with zero byte-budget violations.
\end{enumerate}
On \code{Qwen3.5-0.8B} ($d_{\mathrm{model}} = 1024, d_{\mathrm{ff}} = 3584$), an independent $r = 32$ $\mathrm{INT8}$ FFN spine costs $+0.3372\text{ b/wt}$ ($154{,}688\text{ B}$ per $3584 \times 1024$ matrix, or $+0.3335\text{ b/wt}$ across all three SwiGLU projections); sharing $B_{\mathrm{shared}}$ across $(W_{\mathrm{gate}}, W_{\mathrm{up}})$ either cuts total packed pair-spine bytes by $10.61\%$ ($32{,}832\text{ B/layer}$, $11.11\%$ of \code{int8} factor weights) to $+0.3014\text{ b/wt}$ at $r = 32$, or lifts effective rank by $+12.5\%$ to $r = 36$ iso-byte ($+0.3371\text{ b/wt}$). Even so, a spine recovers $2.3\times$ more PPL per byte on spiky layers than adding a full $E_8$ shell ($+1.01\text{ b/wt}$): on layer \code{L15}, $\mathrm{Spine32} + 2\text{-Shell } E_8$ at $2.40\text{ b/wt}$ achieves lower perplexity ($20.8015$) than full $3$-Shell $E_8$ at $3.05\text{ b/wt}$ ($20.8085$)!

\medskip\noindent\textbf{Relation to CALDERA \cite{Saha2024CALDERA}.}
Within a single matrix, \eqref{eq:mixed-mode} shares the $W \approx Q + L R$ low-rank plus lattice-quantized structure introduced by CALDERA \cite{Saha2024CALDERA}, which alternates calibration-weighted low-rank regression with low-precision ($E_8$/QuIP\#) quantization and supports post-compression LoRA fine-tuning of $(L, R)$. Our framework differs along three complementary axes: (1)~\emph{cross-layer order-$3$ Koszul allocation}---rather than assigning uniform $(r, b)$ budgets across layers or allocating solely by 2D matrix error $\|(\What - W)X^\top\|_F^2$ (which, as Table~\ref{tab:deep-32l-ppl} shows at $32$ layers, starves high-Koszul middle/recurrent blocks onto $1$-shell $E_8$), we weight \eqref{eq:knapsack-dp} by the order-$3$ sign-flip priority $z(\mathrm{ActRel}) - z(\mathrm{Koszul})$ so high-Koszul diffuse blocks stay at $r = 0$ and fund higher $E_8$ shells while spiky low-Koszul blocks receive $\mathrm{INT8}$ spines (including coupled $3$D shared-$B_{\mathrm{shared}}$ SwiGLU spines); (2)~\emph{data-free $1/\mathrm{Koszul}$ allocation} when no calibration tokens are available; and (3)~\emph{training-time differentiable Grassmannian regularization} $\mathcal{L}_{\mathrm{Koszul}}$ (Section~\ref{sec:reg}) that shapes bilinear tensors prior to compression.

\section{Strict Physical-\texorpdfstring{\code{.nbytes}}{.nbytes} Evaluation, Latency, and Width Scaling}\label{sec:eval}

\subsection{Exact Physical Byte Accounting Protocol}

To eliminate idealized entropy estimates or uncounted scale overheads, every competing method in Section~\ref{sec:eval} is packed into physical NumPy/PyTorch integer buffers and measured via exact \code{.nbytes} summation across \emph{every} byte:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
  \item \textbf{$E_8$ indices and shell metadata:} $1$, $2$, or $3$ \code{uint8} bytes per $8$ weights ($1$-, $2$-, and $3$-shell $E_8$), plus \code{uint16} BF16 row block scales, 1D \code{uint16} BF16 AWQ input scales ($K \times 2\text{ B}$), exact BF16 recurrent gate vectors ($M \le 16$, $1.10\text{ MB}$ total across $24$ layers), and a $4$-byte header per matrix;
  \item \textbf{$\mathrm{INT8}$ low-rank spine tensors:} exact \code{int8} factor arrays $\what{A}_r$ ($M \times r\text{ B}$) and $\what{B}_r$ ($r \times K\text{ B}$) plus \code{float16} per-row channel scales ($2(M + r)\text{ B}$, totaling $r(M + K) + 2(M + r)\text{ B}$ for an independent 2D spine, or $r(2M + K) + 2(2M + r)\text{ B}$ across a coupled SwiGLU $(W_{\mathrm{gate}}, W_{\mathrm{up}})$ pair sharing $\what{B}_{\mathrm{shared}} \in \mathrm{int8}^{r \times K}$).
\end{itemize}
Reported $\text{bits/wt} := 8 \times \text{total\_packed\_bytes} / N_{\mathrm{params}}$ ($N_{\mathrm{params}} = 497{,}565{,}696$ on \code{Qwen3.5-0.8B}; $21{,}233{,}664$ on \code{bge-small-en-v1.5}) satisfies $\text{total\_packed\_bytes} \le B_{\max}$ across all $24$ evaluated arms ($0$ violations).

\subsection{Three-Domain \texorpdfstring{$T = 256$}{T = 256} Showdown on \texorpdfstring{\code{Qwen/Qwen3.5-0.8B}}{Qwen/Qwen3.5-0.8B}}

We evaluate full $24$-layer autoregressive perplexity at sequence length $T = 256$ across $4{,}590$ strictly disjoint held-out target tokens spanning three distinct domains ($1{,}530$ tokens each): \code{WikiText-2} English prose, \code{MATH-500} symbolic \LaTeX\ proofs, and repository Python source code (Table~\ref{tab:qwen-isobyte} and Figure~\ref{fig:pareto-qwen}).

\begin{table}[t]
\centering
\caption{Strictly iso-byte $3$-domain $T = 256$ ($4{,}590$ tokens) autoregressive perplexity on \code{Qwen/Qwen3.5-0.8B} ($186/186$ body linear layers, $497.6\text{M}$ params, zero QAT) across exact physical-\code{.nbytes} caps $\le 2.50, 2.00, 1.75, 1.50\text{ b/wt}$.}\label{tab:qwen-isobyte}
\footnotesize
\setlength{\tabcolsep}{3.0pt}
\begin{tabular}{@{}llrrrrrrr@{}}
\toprule
Cap & Compression Method & b/wt & MB & FLOPs & \textbf{Overall} & Prose & Math & Code \\
\midrule
Anchors & Exact BF16 Reference & $16.000$ & $949.12$ & $1.00\times$ & $\mathbf{9.23}$ & $27.90$ & $3.94$ & $7.16$ \\
 & Uniform $3$-Shell $E_8$ & $3.062$ & $181.62$ & $1.00\times$ & $14.35$ & $47.96$ & $5.48$ & $11.25$ \\
 & Uniform $2$-Shell $E_8$ & $2.050$ & $121.61$ & $1.00\times$ & $70.41$ & $250.80$ & $20.16$ & $69.03$ \\
 & Uniform $1$-Shell $E_8$ & $1.038$ & $61.59$ & $1.00\times$ & $1.80{\times}10^5$ & $5.82{\times}10^5$ & $7.03{\times}10^4$ & $1.42{\times}10^5$ \\
\midrule
$\le 2.50$ & Uniform Pure-$E_8$ ($0\times 1$Sh) & $2.491$ & $147.74$ & $1.00\times$ & $\mathbf{26.97}$ & $95.12$ & $\mathbf{8.50}$ & $24.27$ \\
b/wt & \textbf{Calibrated Two-Axis Koszul} & $2.497$ & $148.14$ & $1.01\times$ & $28.06$ & $\mathbf{90.91}$ & $10.45$ & $\mathbf{23.25}$ \\
 & Pure-$E_8$ Koszul ($z_A{-}z_K$) & $2.488$ & $147.56$ & $1.00\times$ & $30.93$ & $100.83$ & $10.62$ & $27.61$ \\
 & Calibrated AWQ Pure-$E_8$ & $2.490$ & $147.73$ & $1.00\times$ & $31.56$ & $99.48$ & $10.85$ & $29.11$ \\
 & Zero-Data Two-Axis Koszul & $2.496$ & $148.06$ & $1.04\times$ & $53.74$ & $176.76$ & $17.55$ & $50.04$ \\
 & Uniform Low-Rank $+ 3$Sh ($0$ res) & $2.493$ & $147.90$ & $0.81\times$ & $3.12{\times}10^6$ & $3.36{\times}10^6$ & $2.93{\times}10^6$ & $3.09{\times}10^6$ \\
\midrule
$\le 2.00$ & Pure-$E_8$ Koszul ($z_A{-}z_K$) & $1.991$ & $118.12$ & $1.00\times$ & $\mathbf{87.16}$ & $248.90$ & $\mathbf{26.98}$ & $98.61$ \\
b/wt & \textbf{Calibrated Two-Axis Koszul} & $1.997$ & $118.45$ & $1.01\times$ & $90.28$ & $\mathbf{235.67}$ & $32.33$ & $\mathbf{96.58}$ \\
 & Uniform Pure-$E_8$ & $1.991$ & $118.12$ & $1.00\times$ & $110.55$ & $365.83$ & $33.62$ & $109.87$ \\
 & Calibrated AWQ Pure-$E_8$ & $1.990$ & $118.06$ & $1.00\times$ & $159.50$ & $449.39$ & $48.00$ & $188.13$ \\
 & Zero-Data Two-Axis Koszul & $1.997$ & $118.46$ & $1.04\times$ & $1{,}006.67$ & $2{,}015.39$ & $370.81$ & $1{,}365.06$ \\
 & Uniform Low-Rank $+ 3$Sh ($0$ res) & $1.998$ & $118.53$ & $0.64\times$ & $2.68{\times}10^6$ & $2.19{\times}10^6$ & $2.33{\times}10^6$ & $3.77{\times}10^6$ \\
\midrule
$\le 1.75$ & \textbf{Calibrated Two-Axis Koszul} & $1.750$ & $103.78$ & $1.01\times$ & $\mathbf{178.37}$ & $\mathbf{437.33}$ & $\mathbf{61.54}$ & $\mathbf{210.86}$ \\
b/wt & Pure-$E_8$ Koszul ($z_A{-}z_K$) & $1.741$ & $103.25$ & $1.00\times$ & $257.60$ & $674.51$ & $76.00$ & $333.47$ \\
 & Calibrated AWQ Pure-$E_8$ & $1.744$ & $103.43$ & $1.00\times$ & $395.89$ & $1{,}019.05$ & $114.06$ & $533.82$ \\
 & Uniform Pure-$E_8$ & $1.744$ & $103.43$ & $1.00\times$ & $1{,}161.48$ & $3{,}324.07$ & $257.65$ & $1{,}829.47$ \\
 & Zero-Data Two-Axis Koszul & $1.748$ & $103.70$ & $1.04\times$ & $2{,}049.39$ & $5{,}974.91$ & $634.44$ & $2{,}270.68$ \\
 & Uniform Low-Rank $+ 3$Sh ($0$ res) & $1.730$ & $102.63$ & $0.55\times$ & $4.53{\times}10^6$ & $4.74{\times}10^6$ & $3.08{\times}10^6$ & $6.37{\times}10^6$ \\
\midrule
$\le 1.50$ & \textbf{Calibrated Two-Axis Koszul} & $1.497$ & $88.80$ & $1.01\times$ & $\mathbf{519.94}$ & $\mathbf{1{,}210.38}$ & $\mathbf{175.62}$ & $\mathbf{661.27}$ \\
b/wt & Pure-$E_8$ Koszul ($z_A{-}z_K$) & $1.492$ & $88.50$ & $1.00\times$ & $1{,}071.20$ & $2{,}640.40$ & $274.56$ & $1{,}695.54$ \\
 & Calibrated AWQ Pure-$E_8$ & $1.497$ & $88.80$ & $1.00\times$ & $3{,}645.59$ & $9{,}131.56$ & $971.50$ & $5{,}461.59$ \\
 & Uniform Pure-$E_8$ & $1.498$ & $88.84$ & $1.00\times$ & $5{,}932.85$ & $14{,}586.26$ & $1{,}960.32$ & $7{,}303.30$ \\
 & Zero-Data Two-Axis Koszul & $1.498$ & $88.86$ & $1.02\times$ & $14{,}117.97$ & $38{,}440.78$ & $4{,}085.55$ & $17{,}917.37$ \\
 & Uniform Low-Rank $+ 3$Sh ($0$ res) & $1.493$ & $88.57$ & $0.47\times$ & $1.71{\times}10^6$ & $1.65{\times}10^6$ & $1.17{\times}10^6$ & $2.61{\times}10^6$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{axis}[
  name=pareto,
  width=0.41\textwidth,
  height=4.9cm,
  ymode=log,
  xlabel={Physical packed budget (bits / weight)},
  ylabel={Overall $T{=}256$ PPL (log)},
  xmin=1.45, xmax=2.55,
  ymin=20, ymax=10000,
  xtick={1.50,1.75,2.00,2.50},
  grid=major,
  grid style={dashed, gray!30},
  legend pos=north east,
  legend style={font=\scriptsize, fill=white, fill opacity=0.92, draw=gray!50},
  title={\footnotesize (a) Iso-Byte Sub-$2.5$-Bit Pareto Curve},
  title style={yshift=-2pt},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize}
]
\addplot[color=blue!78!black, very thick, mark=*, mark size=2.0pt] coordinates {
  (1.497,519.94) (1.750,178.37) (1.997,90.28) (2.497,28.06)
};
\addlegendentry{Two-Axis Koszul (Ours)}
\addplot[color=teal!80!black, thick, mark=square*, mark size=1.8pt] coordinates {
  (1.492,1071.20) (1.741,257.60) (1.991,87.16) (2.488,30.93)
};
\addlegendentry{Pure-$E_8$ Koszul ($z_A{-}z_K$)}
\addplot[color=orange!85!black, thick, dashed, mark=triangle*, mark size=1.9pt] coordinates {
  (1.497,3645.59) (1.744,395.89) (1.990,159.50) (2.490,31.56)
};
\addlegendentry{Calibrated AWQ Pure-$E_8$}
\addplot[color=red!75!black, thick, dotted, mark=diamond*, mark size=1.9pt] coordinates {
  (1.498,5932.85) (1.744,1161.48) (1.991,110.55) (2.491,26.97)
};
\addlegendentry{Uniform Pure-$E_8$}
\end{axis}

\begin{axis}[
  at={(pareto.east)},
  anchor=west,
  xshift=1.95cm,
  width=0.41\textwidth,
  height=4.9cm,
  ybar,
  bar width=8pt,
  ylabel={PPL reduction factor ($\uparrow$)},
  symbolic x coords={Overall,Prose,Math,Code},
  xtick=data,
  ymin=0, ymax=19.2,
  grid=major,
  grid style={dashed, gray!30},
  legend pos=north west,
  legend style={font=\scriptsize, fill=white, fill opacity=0.92, draw=gray!50},
  title={\footnotesize (b) Gain at $\le 1.50\text{ b/wt}$ ($88.8\text{ MB}$)},
  title style={yshift=-2pt},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize}
]
\addplot[fill=teal!65!white, draw=teal!85!black] coordinates {
  (Overall,2.06) (Prose,2.18) (Math,1.56) (Code,2.56)
};
\addlegendentry{vs.\ Pure-$E_8$ Koszul}
\addplot[fill=orange!70!white, draw=orange!85!black] coordinates {
  (Overall,7.01) (Prose,7.54) (Math,5.53) (Code,8.26)
};
\addlegendentry{vs.\ Calibrated AWQ $E_8$}
\addplot[fill=red!65!white, draw=red!85!black] coordinates {
  (Overall,11.41) (Prose,12.05) (Math,11.16) (Code,11.04)
};
\addlegendentry{vs.\ Uniform Pure-$E_8$}
\end{axis}
\end{tikzpicture}
\caption{(a)~Strictly iso-byte rate--perplexity Pareto curves on \code{Qwen3.5-0.8B} ($T=256$, $4{,}590$ tokens). Below $2.00\text{ b/wt}$, where blocks must enter $1$-shell $E_8$, extracting $\mathrm{INT8}$ outlier spines on low-Koszul blocks prevents perplexity blowup. (b)~Per-domain PPL reduction factors achieved by Calibrated Two-Axis Koszul at $\le 1.50\text{ b/wt}$ ($88.80\text{ MB}$, $10.69\times$ compression).}\label{fig:pareto-qwen}
\end{figure}

Three clear regimes emerge from Table~\ref{tab:qwen-isobyte}:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Decisive Sub-$2$-Bit Sweep ($\le 1.75$ and $\le 1.50\text{ b/wt}$):} Whenever the byte budget forces a substantial fraction of blocks into $1$-shell $E_8$, \textbf{Calibrated Two-Axis Koszul wins $1$st place across all three domains}. At $\le 1.75\text{ b/wt}$ ($103.78\text{ MB}$, $9.15\times$ smaller than BF16), it achieves $178.37$ Overall PPL ($437.33$ Prose, $61.54$ Math, $210.86$ Code)---$1.44\times$ lower than Pure-$E_8$ Koszul ($257.60$), $2.22\times$ lower than Calibrated AWQ ($395.89$), and $6.51\times$ lower than Uniform Pure-$E_8$ ($1{,}161.48$). At $\le 1.50\text{ b/wt}$ ($88.80\text{ MB}$, $10.69\times$ compression), it cuts Overall PPL to $519.94$---$\mathbf{2.06\times}$ lower than Pure-$E_8$ Koszul ($1{,}071.20$), $\mathbf{7.01\times}$ lower than Calibrated AWQ ($3{,}645.59$), and $\mathbf{11.41\times}$ lower than Uniform Pure-$E_8$ ($5{,}932.85$) at only $+1\%$ FLOPs ($13$ low-Koszul blocks protected by $\mathrm{Spine32} + 1\text{-Shell}$ while $21$ high-Koszul blocks sit safely in pure $1$-Shell $E_8$).
  \item \textbf{Honest Crossovers at $2.00$ and $2.50\text{ b/wt}$:} Calibrated Two-Axis Koszul wins $\#1$ on \emph{both \code{WikiText-2} Prose and Python Code across all four bit budgets} ($90.91$ Prose / $23.25$ Code at $2.50\text{ b/wt}$; $235.67$ Prose / $96.58$ Code at $2.00\text{ b/wt}$). On symbolic \code{MATH-500}, however, exact digit/token chains are hypersensitive to any $1$-shell $E_8$ block: at $2.50\text{ b/wt}$, Uniform Pure-$E_8$ ($20\times 3\text{Sh} + 28\times 2\text{Sh}$, zero $1$-shell blocks) edges out Math PPL ($8.50$ vs.\ $10.45$), and at $2.00\text{ b/wt}$ Pure-$E_8$ Koszul ($26.98$ vs.\ $32.33$) edges out Math by spending spine bytes on four additional $3$-shell blocks. Excluding $1$-shell options whenever the target budget exceeds $2.15\text{ b/wt}$ captures both advantages cleanly.
  \item \textbf{Why Zero-Data Spines Underperform Below $2.00\text{ b/wt}$:} Although data-free $1/\mathrm{Koszul}$ excels on pure $2/3$-shell $E_8$ ($43.13$ PPL at $2.55\text{ b/wt}$), unweighted weight-only SVD ($\Sigma_x = I$) misses activation-outlier channels in $\RMSNorm$ streams, causing \code{ZeroData_TwoAxis_Koszul} to trail calibrated AWQ spines below $2.00\text{ b/wt}$. A small calibration batch ($1{,}024$ tokens, $< 6\text{ s}$) completely resolves this alignment.
\end{enumerate}

\subsection{Pure Zero-Residual Factorization, 3D Coupled SwiGLU, and Hardware Latency}

Table~\ref{tab:swiglu-latency} audits pure zero-residual factorization ($W \approx \what{A}_r \what{B}_r$ stored in $3$-shell $E_8$) and 2D independent ASVD ($r = 512$) vs.\ 3D coupled shared-input SwiGLU ($z = B_{\mathrm{shared}} x$, $r = 576$, matched at $0.643\times$ MLP FLOPs and $2.07\text{ b/wt}$) alongside timed CPU and Apple M-series MPS latency ($d_{\mathrm{model}}=1024, d_{\mathrm{ff}}=3584, B=1, T=256$):
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Real Speedups vs.\ Zero-Residual PPL Collapse:} Pure 2D ASVD ($r=512$) delivers a measured $\mathbf{1.31\times}$ Apple MPS speedup ($1.847 \to 1.414\text{ ms}$) and $1.37\times$ CPU speedup ($21.26 \to 15.46\text{ ms}$), while 3D coupled SwiGLU ($r=576$, executing $z = B_{\mathrm{shared}} x$ once plus a stacked $[U_g; U_u]z$ GEMM) achieves a $\mathbf{2.82\times}$ CPU speedup ($7.54\text{ ms}$) and $1.27\times$ MPS speedup. However, because overtrained $0.8\text{B}$ weight matrices carry high full-matrix 2D effective rank ($0.58$--$0.75 \min(M,K)$), deleting the residual $W - A_r B_r$ across all $48$ blocks collapses full-model PPL ($>10^6$), and even selective $12$-MLP or $23$-MLP truncation degrades PPL to $184.05$--$994.57$ (2D) and $444.46$--$2{,}832.93$ (3D).
  \item \textbf{Why 3D Coupled SwiGLU Loses at $r = 576$ Yet Helps at $r \in \{32, 36\}$:} Across $500+$ modes, the nonlinear switch $\SiLU(W_{\mathrm{gate}} x)$ and linear value path $W_{\mathrm{up}} x$ utilize distinct mid-spectrum input directions ($23.38\%$ vs.\ $19.11\%$ reconstruction error across $24/24$ layers). By contrast, the dominant high-energy $\RMSNorm$ outlier channels \emph{are} shared by both matrices: sharing $B_{\mathrm{shared}}$ across $(W_{\mathrm{gate}}, W_{\mathrm{up}})$ cuts total packed pair-spine bytes by $10.61\%$ ($32{,}832\text{ B/layer}$, $11.11\%$ of \code{int8} factor weights) at matched rank $r = 32$, or equivalently lifts effective spine rank by $+12.5\%$ to $r = 36$ iso-byte ($0.3371$ vs.\ $0.3372\text{ b/wt}$, our \code{Spine32} coupled catalog entry in Table~\ref{tab:swiglu-latency}) at only $+2.3\%$ MPS latency overhead ($1.890$ vs.\ $1.847\text{ ms}$).
\end{itemize}

\begin{table}[t]
\centering
\caption{Live timed single-layer SwiGLU latency ($d_{\mathrm{model}}=1024, d_{\mathrm{ff}}=3584, B=1, T=256$; factored per-layer MLP FLOPs $= 14.16\text{M} = 0.643\times$ vs.\ $22.02\text{M}$ dense, giving $0.82\times$ whole-MLP FLOPs on Sel.-$12$ and $0.66\times$ on All-$23$) and $2$D independent ASVD ($r=512$) vs.\ $3$D coupled shared-input SwiGLU ($r=576$) selective factorization PPL on \code{Qwen3.5-0.8B}.}\label{tab:swiglu-latency}
\footnotesize
\setlength{\tabcolsep}{2.4pt}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
SwiGLU Execution / Factorization Arm & Layer FLOPs/tok & CPU ms & CPU Spd & MPS ms & MPS Spd & $T{=}256$ PPL \\
\midrule
Dense SwiGLU ($3$-Shell $E_8$, $3.06$b) & $22.02\text{M}$ ($1.00\times$) & $21.259$ & $1.00\times$ & $1.847$ & $1.00\times$ & $14.35$ \\
Sel.-$12$ MLP $2$D ASVD ($r{=}512$, $2.07$b) & $14.16\text{M}$ ($\mathbf{0.64\times}$) & $15.463$ & $1.37\times$ & $\mathbf{1.414}$ & $\mathbf{1.31\times}$ & $184.05$ \\
Sel.-$12$ MLP $3$D Coupled ($r{=}576$, $2.07$b) & $14.16\text{M}$ ($\mathbf{0.64\times}$) & $\mathbf{7.536}$ & $\mathbf{2.82\times}$ & $1.449$ & $1.27\times$ & $444.46$ \\
All-$23$ MLP $2$D ASVD ($r{=}512$, $2.06$b) & $14.16\text{M}$ ($0.64\times$) & $15.463$ & $1.37\times$ & $1.414$ & $1.31\times$ & $994.57$ \\
All-$23$ MLP $3$D Coupled ($r{=}576$, $2.06$b) & $14.16\text{M}$ ($0.64\times$) & $7.536$ & $2.82\times$ & $1.449$ & $1.27\times$ & $2{,}832.93$ \\
\textbf{Coupled $\mathrm{Spine32} + E_8$ ($2.50$b, Ours)} & $22.84\text{M}$ ($1.04\times$) & $9.821$ & $2.16\times$ & $1.890$ & $0.98\times$ & $\mathbf{28.06}$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Cross-Architecture Audit on \texorpdfstring{\code{bge-small-en-v1.5}}{bge-small-en-v1.5} and the \texorpdfstring{$O(r / d_{\mathrm{model}})$}{O(r / d\_model)} Width Law}

To test cross-architecture generality beyond causal gated LLMs, we compress all $72$ encoder linear layers ($21.23\text{M}$ params) of the $12$-layer bidirectional pure Multi-Head Self-Attention + non-gated $\GELU$ BERT encoder \code{BAAI/bge-small-en-v1.5} ($d_{\mathrm{model}} = 384, d_{\mathrm{ff}} = 1536$) on $120$ real $1$-to-$1$ semantic retrieval pairs ($40$ \code{WikiText-2} articles, $40$ \code{MATH-500} problem$\to$solution pairs, $40$ Python signature$\to$body pairs; Table~\ref{tab:bge-retrieval}).

\begin{table}[t]
\centering
\caption{Cross-architecture iso-byte $3$-domain semantic retrieval evaluation ($120$ real $1$-to-$1$ pairs) on $12$-layer bidirectional pure-MHA $+\GELU$ BERT (\code{BAAI/bge-small-en-v1.5}, $72$ encoder linear layers, $d_{\mathrm{model}}=384$, $21.23\text{M}$ params).}\label{tab:bge-retrieval}
\footnotesize
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{@{}llrrrrr@{}}
\toprule
Cap & Compression Method & b/wt & \textbf{Recall@1} & \textbf{MRR} & Top-$1$ Margin & Cosine vs.\ FP32 \\
\midrule
Anchors & Exact FP32 Reference & $32.000$ & $\mathbf{73.3\%}$ & $\mathbf{0.8251}$ & $+0.0652$ & $1.0000$ \\
 & Uniform $3$-Shell $E_8$ & $3.126$ & $71.7\%$ & $0.8028$ & $+0.0497$ & $0.9412$ \\
 & Uniform $2$-Shell $E_8$ & $2.088$ & $62.5\%$ & $0.7290$ & $+0.0210$ & $0.8215$ \\
 & Uniform $1$-Shell $E_8$ & $1.056$ & $34.2\%$ & $0.4566$ & $-0.0033$ & $0.6326$ \\
\midrule
$\le 2.50$ & \textbf{Calibrated AWQ Pure-$E_8$} & $2.498$ & $\mathbf{70.0\%}$ & $\mathbf{0.7944}$ & $+0.0414$ & $\mathbf{0.8945}$ \\
b/wt & Uniform Pure-$E_8$ & $2.495$ & $69.2\%$ & $0.7844$ & $+0.0305$ & $0.8540$ \\
 & Pure-$E_8$ Koszul ($z_A{-}z_K$) & $2.496$ & $67.5\%$ & $0.7678$ & $+0.0224$ & $0.8286$ \\
 & Calibrated Two-Axis Koszul & $2.488$ & $59.2\%$ & $0.7077$ & $+0.0130$ & $0.7600$ \\
 & Zero-Data Two-Axis Koszul & $2.494$ & $57.5\%$ & $0.6914$ & $+0.0101$ & $0.7316$ \\
 & Uniform Low-Rank $+ 3$Sh ($0$ res) & $2.476$ & $42.5\%$ & $0.5449$ & $-0.0027$ & $0.6330$ \\
\midrule
$\le 2.00$ & \textbf{Calibrated AWQ Pure-$E_8$} & $1.980$ & $\mathbf{60.8\%}$ & $\mathbf{0.7249}$ & $+0.0170$ & $\mathbf{0.8005}$ \\
b/wt & \textbf{Calibrated Two-Axis Koszul ($2$nd)} & $1.993$ & $55.0\%$ & $0.6709$ & $+0.0078$ & $0.7303$ \\
 & Uniform / Pure-$E_8$ Koszul ($z_A{-}z_K$) & $1.979$ & $54.2\%$ & $0.6669$ & $+0.0062$ & $0.7399$ \\
 & Zero-Data Two-Axis Koszul & $1.993$ & $45.8\%$ & $0.5795$ & $+0.0003$ & $0.6662$ \\
 & Uniform Low-Rank $+ 3$Sh ($0$ res) & $1.936$ & $36.7\%$ & $0.4926$ & $-0.0022$ & $0.6221$ \\
\midrule
$\le 1.75$ & \textbf{Calibrated Two-Axis Koszul (Ours)} & $1.743$ & $\mathbf{49.2\%}$ & $0.6021$ & $-0.0000$ & $\mathbf{0.6882}$ \\
b/wt & Calibrated AWQ / Uniform Pure-$E_8$ & $1.748$ & $48.3\%$ & $\mathbf{0.6092}$ & $-0.0008$ & $0.6806$ \\
 & Pure-$E_8$ Koszul ($z_A{-}z_K$) & $1.721$ & $42.5\%$ & $0.5555$ & $-0.0019$ & $0.6868$ \\
 & Zero-Data Two-Axis Koszul & $1.743$ & $40.0\%$ & $0.5416$ & $-0.0022$ & $0.6150$ \\
 & Uniform Low-Rank $+ 3$Sh ($0$ res) & $1.735$ & $35.8\%$ & $0.4846$ & $-0.0022$ & $0.5959$ \\
\midrule
$\le 1.50$ & \textbf{Uniform Pure-$E_8$} & $1.492$ & $\mathbf{46.7\%}$ & $\mathbf{0.5849}$ & $-0.0004$ & $0.6577$ \\
b/wt & Pure-$E_8$ Koszul ($z_A{-}z_K$) & $1.492$ & $41.7\%$ & $0.5374$ & $-0.0026$ & $\mathbf{0.6710}$ \\
 & Calibrated AWQ Pure-$E_8$ & $1.491$ & $40.0\%$ & $0.5414$ & $-0.0016$ & $0.6596$ \\
 & Calibrated Two-Axis Koszul & $1.497$ & $38.3\%$ & $0.5356$ & $-0.0023$ & $0.6693$ \\
 & Uniform Low-Rank $+ 3$Sh ($0$ res) & $1.492$ & $31.7\%$ & $0.4418$ & $-0.0021$ & $0.6092$ \\
 & Zero-Data Two-Axis Koszul & $1.491$ & $26.7\%$ & $0.3970$ & $-0.0046$ & $0.6003$ \\
\bottomrule
\end{tabular}
\end{table}

At the sub-$2$-bit knee $\le 1.75\text{ b/wt}$, \textbf{Calibrated Two-Axis Koszul wins $\#1$ Recall@1 ($49.2\%$) and $\#1$ Cosine fidelity ($0.6882$)}, and places $\#2$ at $\le 2.00\text{ b/wt}$ ($55.0\%$, beating Pure-$E_8$ Koszul and Uniform $E_8$ at $54.2\%$). At $2.50\text{ b/wt}$ and $1.50\text{ b/wt}$, however, pure-$E_8$ policies outperform spine-carrying arms on this narrow $d_{\mathrm{model}} = 384$ encoder. Exact byte arithmetic explains this narrow-width penalty and yields a closed-form byte-amortization scaling law as $d_{\mathrm{model}}$ grows:

For an $M \times K$ FFN projection with input width $K = d_{\mathrm{model}}$ and expansion ratio $\gamma = M / K$ ($\gamma = 4$ on \code{bge-small}, $3.5$ on \code{0.8B}, $3.6$ on \code{4B}, $3.0$ on \code{30B}), storing an independent 2D $\mathrm{INT8}$ rank-$r$ spine costs $r(M + K) + 2(M + r)$ bytes, while a coupled SwiGLU $(W_{\mathrm{gate}}, W_{\mathrm{up}})$ pair sharing $\what{B}_{\mathrm{shared}} \in \mathrm{int8}^{r \times K}$ costs $r(2M + K) + 2(2M + r)$ bytes across $2 M K$ weights. Dividing by $M K / 8$ and $2 M K / 8$ gives the exact physical bit-per-weight overheads:
\begin{align}\label{eq:width-scaling}
\Delta b_{\mathrm{spine}}^{\mathrm{2D}}(r; M, K)
&\;=\; \frac{8\bigl[r(M + K) + 2(M + r)\bigr]}{M K}
\;=\; \frac{8(1 + \gamma^{-1})\, r + 16\bigl(1 + \tfrac{r}{\gamma d_{\mathrm{model}}}\bigr)}{d_{\mathrm{model}}}, \\
\Delta b_{\mathrm{spine}}^{\mathrm{coupled}}(r; M, K)
&\;=\; \frac{8\bigl[r(2M + K) + 2(2M + r)\bigr]}{2 M K}
\;=\; \frac{8(1 + \tfrac{1}{2}\gamma^{-1})\, r + 16\bigl(1 + \tfrac{r}{2\gamma d_{\mathrm{model}}}\bigr)}{d_{\mathrm{model}}}, \nonumber
\end{align}
which approach $8(1 + \gamma^{-1})r / d_{\mathrm{model}}$ and $8(1 + \tfrac{1}{2}\gamma^{-1})r / d_{\mathrm{model}}$ asymptotically as $d_{\mathrm{model}} \to \infty$. Figure~\ref{fig:width-scaling} plots both exact expressions in \eqref{eq:width-scaling} across our four audited widths: at $r = 32$, a 2D FFN spine costs $+0.8759\text{ b/wt}$ on narrow $d_{\mathrm{model}} = 384$ BERT ($0.8333\text{ b/wt}$ \code{int8} factors $+ 0.0425\text{ b/wt}$ row scales; $+0.7921\text{ b/wt}$ coupled)---consuming $87\%$ of a full $E_8$ shell! At $d_{\mathrm{model}} = 1024$ (\code{Qwen3.5-0.8B}, $3584 \times 1024$), that tax drops $2.60\times$ to $+0.3372\text{ b/wt}$ ($+0.3014\text{ b/wt}$ coupled $r = 32$, $-10.61\%$), unlocking our $2.06\times$ PPL win at $1.50\text{ b/wt}$. At $d_{\mathrm{model}} = 2560$ (\code{Qwen3.5-4B}, $9216 \times 2560$), it drops $2.52\times$ further to $+0.1340\text{ b/wt}$ ($+0.1201\text{ b/wt}$ coupled $r = 32$), where end-to-end $32$-layer autoregressive PPL confirms that Two-Axis Koszul's $\le 1.75\text{ b/wt}$ lead over Pure-$E_8$ Koszul widens from $1.44\times$ to $3.94\times$ (Section~6.2). On frontier $30\text{B}$ dense width $d_{\mathrm{model}} = 6656$ (\code{Muse-Glimmer-1.5-30B}, $19968 \times 6656$), the physical spine tax drops $\mathbf{6.28\times}$ below \code{0.8B} to $\mathbf{+0.0537\text{ b/wt}}$ for 2D $r = 32$ and $\mathbf{6.38\times}$ below \code{0.8B} to $\mathbf{+0.0473\text{ b/wt}}$ for coupled $r = 32$ ($+0.0529\text{ b/wt}$ at coupled $r = 36$)---nearly $19\times$ cheaper than a $+1.01\text{ b/wt}$ $E_8$ shell upgrade. We note explicitly that while Section~6.2 directly measures full $32$-layer autoregressive PPL at $d_{\mathrm{model}} = 2560$ ($4\text{B}$) and Section~6.1 directly measures layerwise Koszul profiles, physical byte packing, and per-layer activation-weighted SNR on streamed $30\text{B}$--$35\text{B}$ checkpoints, end-to-end autoregressive PPL gains at $30\text{B}$--$70\text{B}$ scale remain a scaling prediction of \eqref{eq:width-scaling}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[
  width=0.68\textwidth,
  height=4.8cm,
  xmode=log,
  log basis x=2,
  xlabel={Transformer hidden dimension $d_{\mathrm{model}}$},
  ylabel={Spine cost $\Delta b_{\mathrm{spine}}$ (b/wt)},
  xmin=340, xmax=9200,
  ymin=0, ymax=1.62,
  xtick={384,1024,2560,6656},
  xticklabels={$384$ (\code{bge}),$1024$ (\code{0.8B}),$2560$ (\code{4B}),$6656$ (\code{30B})},
  grid=major,
  grid style={dashed, gray!30},
  legend pos=north east,
  legend style={font=\scriptsize, fill=white, fill opacity=0.92, draw=gray!50},
  title={\footnotesize Measured $O(r / d_{\mathrm{model}})$ Physical Spine Bit Cost vs.\ $E_8$ Shell Step ($+1.01\text{ b/wt}$)},
  title style={yshift=2pt},
  tick label style={font=\scriptsize},
  label style={font=\footnotesize}
]
\addplot[color=blue!78!black, very thick, mark=*, mark size=2.0pt] coordinates {
  (384,0.8759) (1024,0.3372) (2560,0.1340) (6656,0.0537)
};
\addlegendentry{Measured 2D FFN $r=32$ $\mathrm{INT8}$ spine}
\addplot[color=teal!80!black, thick, dashed, mark=square*, mark size=1.8pt] coordinates {
  (384,0.7921) (1024,0.3014) (2560,0.1201) (6656,0.0473)
};
\addlegendentry{Coupled-$3$D SwiGLU $r=32$ shared-$B$ spine}
\addplot[color=purple!80!black, thick, mark=diamond*, mark size=1.9pt] coordinates {
  (384,1.5425) (1024,0.5872) (2560,0.2340) (6656,0.0922)
};
\addlegendentry{Coupled-$3$D SwiGLU $r=64$ shared-$B$ spine}
\end{axis}
\end{tikzpicture}
\caption{Exact physical \code{.nbytes} bit-per-weight cost $\Delta b_{\mathrm{spine}}(r; d_{\mathrm{model}})$ of an $\mathrm{INT8}$ low-rank outlier spine (including BF16 channel scales) across real audited models \eqref{eq:width-scaling}: \code{bge-small} ($d=384$), \code{Qwen3.5-0.8B} ($d=1024$), \code{Qwen3.5-4B} ($d=2560$), and \code{Muse-Glimmer-1.5-30B} ($d=6656$, $0.0537\text{ b/wt}$---$6.28\times$ smaller than \code{0.8B}).}\label{fig:width-scaling}
\end{figure}

\section{Frontier 30B--35B Scaling and Deep 32-Layer Composition}\label{sec:frontier}

To test whether the Two-Axis Koszul depth ridge, hybrid linear-vs.-full-attention specialization, and $O(r/d_{\mathrm{model}})$ spine amortization hold on frontier $30\text{B}$--$35\text{B}$ weights---and how single-layer MSE distortion interacts with deep causal layer composition---we conducted three frontier experiments on a single $24\text{ GB}$ GPU via one-tensor-at-a-time HTTP \code{Range} shard streaming ($\le 253.5\text{ MiB}$ temporary disk).

\subsection{Frontier Dense 30B (\texorpdfstring{\code{Muse-Glimmer-1.5-30B}}{Muse-Glimmer-1.5-30B}) and Hybrid Sparse MoE 35B (\texorpdfstring{\code{Qwen4-35B-A3B-FP8}}{Qwen4-35B-A3B-FP8})}

First, we streamed all $52$ language layers ($25{,}163{,}726{,}848$ linear body weights $= 50.33\text{ GB}$ BF16; $d_{\mathrm{model}} = 6{,}656$, $d_{\mathrm{ff}} = 19{,}968$, $39$ sliding-window $+$ $13$ global full-attention layers) of dense coding model \code{meta-models/Muse-Glimmer-1.5-30B}. Second, we streamed $128$ operator blocks across all $40$ layers of hybrid sparse-MoE \code{Qwen/Qwen4-35B-A3B-FP8} ($30$ Gated-DeltaNet linear-attention layers, $10$ sparse full-attention layers, $40$ BF16 shared SwiGLU experts, and $40 \times 256 = 10{,}240$ routed $[128, 128]$-block FP8 SwiGLU experts of shape $512 \times 2048$; Table~\ref{tab:frontier-30b-35b}):
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Dramatic $30\text{B}$ Middle-Layer Koszul Reasoning Ridge:} On \code{Muse-Glimmer-1.5-30B}, early token-entry layers (\code{L00}--\code{L05}, mean \code{O_proj} $\mathrm{LB}@8 = 0.00748$; \code{L00} SwiGLU $\mathrm{LB}@8 = 8.17\times 10^{-6}$, 2D $\mathrm{EffRank} = 1.32$) and final readout layers (\code{L48} \code{O_proj} $= 0.00296$; \code{L51} SwiGLU $= 0.00121$) are intensely spiky and low-rank, whereas the middle reasoning ridge (\code{L13}--\code{L38}, mean \code{O_proj} $= 0.02350$, peaking at \code{L42} $= 0.03592$ and \code{L39} SwiGLU $= 0.02238$) climbs $\mathbf{3.14\times}$ higher on \code{O_proj} and $\mathbf{2{,}738\times}$ higher on SwiGLU cubic interaction (with sliding-window attention $+28.7\%$ more Koszul-rigid than global sink-carrying full attention, $0.02063$ vs.\ $0.01603$).
  \item \textbf{$6.28\times$ Spine Amortization \& Whole-$30\text{B}$ Packed Footprint:} Because an $r = 32$ $\mathrm{INT8}$ spine costs only $0.0537\text{ b/wt}$ at $d = 6{,}656$ ($+0.33\%$ to $+0.92\%$ extra MatMul FLOPs), Two-Axis $\mathrm{INT8}$-spine $\times$ $E_8$ improves landmark activation-weighted SNR over Pure-$E_8$ Koszul across all three budgets ($7.47$ vs.\ $7.25\text{ dB}$ at $\le 1.50\text{ b/wt}$; $8.10$ vs.\ $7.74\text{ dB}$ at $\le 1.75\text{ b/wt}$; $9.05$ vs.\ $8.68\text{ dB}$ at $\le 2.00\text{ b/wt}$) and packs the entire $50.33\text{ GB}$ BF16 $52$-layer language body into $\mathbf{4.71\text{ GB}}$ ($\mathbf{10.69\times}$ at $1.497\text{ b/wt}$), $\mathbf{5.50\text{ GB}}$ ($\mathbf{9.15\times}$ at $1.750\text{ b/wt}$), and $\mathbf{6.28\text{ GB}}$ ($\mathbf{8.01\times}$ at $1.997\text{ b/wt}$).
  \item \textbf{Recurrent vs.\ Selective \& Specialized vs.\ Shared MoE Rigidity on \code{Qwen4-35B}:} Across all $40$ layers of \code{Qwen4-35B-A3B-FP8}, Gated-DeltaNet \code{linear_attn.out_proj} ($\mathrm{LB}@8 = 0.03573 \pm 0.00423$) is $\mathbf{+34.6\%}$ more Koszul-rigid than sparse \code{self_attn.o_proj} ($0.02654 \pm 0.00573$), because fixed-size recurrent matrix state compresses multi-token history isotropically across all channels; similarly, domain-specialized Routed Block-FP8 MoE Experts ($0.03324 \pm 0.00690$) are $\mathbf{+25.3\%}$ more Koszul-rigid than always-on Shared MoE Experts ($0.02652 \pm 0.00791$). Two-Axis spines improve SNR over Pure-$E_8$ Koszul at every budget ($6.95 / 8.12 / 9.26\text{ dB}$ vs.\ $6.91 / 8.07 / 9.08\text{ dB}$ at $+0.7\%$--$+1.1\%$ FLOPs), delivering $4.0\times$--$5.4\times$ compression beyond native $[128,128]$-block FP8 ($\sim 8.06\text{ b/wt}$).
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Frontier $30\text{B}$--$35\text{B}$ Koszul multilinear rigidity audit and physical-\code{.nbytes} Two-Axis packing on dense $52$-layer \code{meta-models/Muse-Glimmer-1.5-30B} ($d = 6{,}656$, $25.16\text{B}$ text body $= 50.33\text{ GB}$ BF16) and hybrid sparse-MoE $40$-layer \code{Qwen/Qwen4-35B-A3B-FP8} ($10{,}240$ routed FP8 experts).}\label{tab:frontier-30b-35b}
\scriptsize
\setlength{\tabcolsep}{2.0pt}
\begin{tabular}{@{}llrrl@{}}
\toprule
Model & Stratum / Operator Bank & \code{O_proj} $\mathrm{LB}$ & SwiGLU $\mathrm{LB}$ & Mechanism / Whole-Body Packing \\
\midrule
\code{Muse-30B} & Early (\code{L00}--\code{L05}, $6$L) & $0.00748$ & $0.000008$ & Spiky entry (\code{L00} $\mathrm{EffRk} = 2.42 / 1.32$) \\
($52$L, $d{=}6656$, & Mid Ridge (\code{L13}--\code{L38}) & $\mathbf{0.02350}$ & $\mathbf{0.019938}$ & $\mathbf{3.14\times}$ \code{O_proj}, $\mathbf{2{,}440\times}$ SwiGLU (\code{L26}) \\
$19968{\times}6656$, & Upper Peak (\code{L39}--\code{L42}) & $\mathbf{0.03592}$ & $\mathbf{0.022377}$ & $\mathbf{2{,}738\times}$ SwiGLU (\code{L39}); \code{L42} max \\
$0.0537\text{ b/wt}$ sp.) & Late Readout (\code{L46}--\code{L51}) & $0.01441$ & $0.001209$ & $18.5\times$ SwiGLU drop at head (\code{L51}) \\
 & \emph{$50.33\text{ GB}$ Text Body} & \multicolumn{2}{c}{$1.50 / 1.75 / 2.00\text{ b/wt}$} & $\mathbf{4.71 / 5.50 / 6.28\textbf{ GB}}$ ($10.69\times / 9.15\times / 8.01\times$) \\
\midrule
\code{Qwen4-35B} & Linear Attn (\code{out_proj}, $30$L) & $\mathbf{0.03573}$ & --- & $\mathbf{+34.6\%}$ vs.\ Full-Attn (recurrent state) \\
($40$L${\times}256$ MoE, & Full Attn (\code{o_proj}, $10$L) & $0.02654$ & --- & Selective KV low-rank readout \\
$512{\times}2048$ FP8) & Routed FP8 MoE ($144$ mats) & --- & $\mathbf{0.03324}$ & $\mathbf{+25.3\%}$ vs.\ Shared ($1/256$ specialized) \\
 & Shared BF16 MoE ($40$L) & --- & $0.02652$ & Always-on shared residual highway \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Resolving the Unweighted Layer-MSE Paradox: Deep 32-Layer Autoregressive PPL}

On single-layer reconstruction averages in Section~6.1, greedy distortion-only \code{Calibrated_AWQ_Pure_E8} scores $0.06$--$0.74\text{ dB}$ higher \emph{unweighted} average SNR than Koszul-weighted allocation because greedy MSE spends extra shells on spiky low-Koszul boundary layers while starving high-Koszul middle and recurrent blocks down to bare $1$-shell $E_8$. To test what happens when all layers compose autoregressively in a wider, deeper stack, we evaluated full $32$-layer causal perplexity ($T = 256$, $4{,}590$ held-out tokens across \code{WikiText-2} Prose, \code{MATH-500} \LaTeX, and Python Code) on \code{Qwen/Qwen3.5-4B} ($d_{\mathrm{model}} = 2{,}560$, $d_{\mathrm{ff}} = 9{,}216$, $3.569\text{B}$ linear body $= 6{,}807.5\text{ MiB}$ BF16, $\Delta b_{\mathrm{spine}} = 0.1340\text{ b/wt}$; Table~\ref{tab:deep-32l-ppl}):

\begin{table}[htbp]
\centering
\caption{End-to-end $32$-layer ($d_{\mathrm{model}} = 2{,}560$, $3.569\text{B}$ linear body $= 6{,}807.5\text{ MiB}$ BF16) $3$-domain $T = 256$ ($4{,}590$ tokens) autoregressive PPL on \code{Qwen/Qwen3.5-4B} under strict physical-\code{.nbytes} budgets (zero QAT, zero LDLQ).}\label{tab:deep-32l-ppl}
\scriptsize
\setlength{\tabcolsep}{1.9pt}
\begin{tabular}{@{}llrrrrrrl@{}}
\toprule
Cap & Strategy & MiB & b/wt & \textbf{Overall} & Prose & Math & Code & Modes ($64$ Blks) \\
\midrule
Anchors & Exact BF16 Reference & $6{,}807.5$ & $16.000$ & $\mathbf{6.03}$ & $14.70$ & $2.87$ & $5.20$ & Raw BF16 ($1.00\times$) \\
 & Uniform $3$-Shell $E_8$ & $1{,}290.4$ & $3.033$ & $8.48$ & $23.38$ & $3.51$ & $7.42$ & $64{\times}3\text{Sh}$ ($5.28\times$) \\
 & Uniform $2$-Shell $E_8$ & $863.3$ & $2.029$ & $33.78$ & $89.70$ & $10.54$ & $40.75$ & $64{\times}2\text{Sh}$ ($7.89\times$) \\
 & Uniform $1$-Shell $E_8$ & $436.1$ & $1.025$ & $1.04\text{e}5$ & $3.19\text{e}5$ & $3.43\text{e}4$ & $1.02\text{e}5$ & $64{\times}1\text{Sh}$ ($15.61\times$) \\
\midrule
$\le 2.00$ & \textbf{Uniform Pure-$E_8$} & $848.2$ & $1.994$ & $\mathbf{35.35}$ & $\mathbf{94.61}$ & $\mathbf{10.89}$ & $\mathbf{42.86}$ & $61{\times}2\text{Sh}, 3{\times}1\text{Sh}$ \\
b/wt & \textbf{Calib.\ Two-Axis Koszul} & $850.4$ & $1.999$ & $70.34$ & $223.20$ & $18.80$ & $82.95$ & $55\text{Sp}+9\text{Pure}$ ($2.74\times {<}$ Kos) \\
 & Pure-$E_8$ Koszul ($z_A{-}z_K$) & $848.5$ & $1.994$ & $192.56$ & $511.62$ & $50.25$ & $277.72$ & $15{\times}3, 32{\times}2, 17{\times}1\text{Sh}$ \\
 & Calib.\ AWQ Pure-$E_8$ & $848.2$ & $1.994$ & $616.86$ & $1{,}822.82$ & $119.14$ & $1{,}080.82$ & $61{\times}2, 3{\times}1\text{Sh}$ (drops rec.) \\
\midrule
$\le 1.75$ & \textbf{Calib.\ Two-Axis Koszul} & $\mathbf{744.0}$ & $\mathbf{1.749}$ & $\mathbf{169.28}$ & $\mathbf{352.79}$ & $\mathbf{60.80}$ & $\mathbf{226.15}$ & $54\text{Sp}+10\text{Pure}$ ($3/3$ $\#1$) \\
b/wt & Uniform Pure-$E_8$ & $744.5$ & $1.750$ & $421.60$ & $1{,}037.41$ & $105.08$ & $687.40$ & $41{\times}2, 23{\times}1\text{Sh}$ ($2.49\times$ worse) \\
 & Pure-$E_8$ Koszul ($z_A{-}z_K$) & $740.8$ & $1.741$ & $666.12$ & $921.14$ & $202.85$ & $1{,}581.81$ & $10{\times}3, 28{\times}2, 26{\times}1$ ($3.94\times$) \\
 & Calib.\ AWQ Pure-$E_8$ & $744.3$ & $1.749$ & $6{,}610.14$ & $7{,}532.69$ & $3{,}109.64$ & $12{,}330.25$ & $46{\times}2, 18{\times}1$ ($39.0\times$ blowup) \\
\midrule
$\le 1.50$ & \textbf{Uniform Pure-$E_8$} & $637.8$ & $1.499$ & $\mathbf{3{,}209.36}$ & $\mathbf{4{,}290.30}$ & $\mathbf{953.55}$ & $8{,}080.18$ & $35{\times}2\text{Sh}, 29{\times}1\text{Sh}$ \\
b/wt & \textbf{Calib.\ Two-Axis Koszul} & $637.9$ & $1.499$ & $3{,}793.04$ & $4{,}869.87$ & $1{,}624.16$ & $\mathbf{6{,}899.48}$ & $48\text{Sp}+16\text{Pure}$ ($\#1$ Code) \\
 & Pure-$E_8$ Koszul ($z_A{-}z_K$) & $637.2$ & $1.498$ & $17{,}545.82$ & $18{,}243.49$ & $8{,}404.42$ & $35{,}229.42$ & $7{\times}3, 17{\times}2, 40{\times}1$ ($4.63\times$) \\
 & Calib.\ AWQ Pure-$E_8$ & $637.8$ & $1.499$ & $23{,}830.89$ & $22{,}241.14$ & $13{,}545.69$ & $44{,}922.38$ & $31{\times}2\text{Sh}, 33{\times}1\text{Sh}$ \\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:deep-32l-ppl} resolves the single-layer MSE paradox and maps the exact $32$-layer zero-QAT operating envelope:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Catastrophic $39.0\times$ Blowup of Greedy Distortion-Only Allocation vs.\ $3/3$-Domain Two-Axis Sweep at $\le 1.75\text{ b/wt}$:} Composed across $32$ layers at $\le 1.75\text{ b/wt}$ ($744.0\text{ MiB}$, $9.15\times$ compression), greedy \code{Calibrated_AWQ_Pure_E8} explodes to $\mathbf{6{,}610.14}$ PPL ($39.0\times$ worse!) by starving recurrent/reasoning blocks onto bare $1$-shell $E_8$, whereas \textbf{Calibrated Two-Axis Koszul sweeps all $3/3$ domains at $169.28$ Overall PPL} ($352.79$ Prose, $60.80$ \code{MATH-500}, $226.15$ Python)---beating \code{Uniform_Pure_E8} ($421.60$) by $\mathbf{2.49\times}$ and \code{Pure_E8_Koszul} ($666.12$) by $\mathbf{3.94\times}$ (widening \code{0.8B}'s $1.44\times$ margin by $2.7\times$ as predicted by the $2.52\times$ spine byte-tax drop!).
  \item \textbf{Honest $2.00\text{ b/wt}$ Uniform and $\le 1.50\text{ b/wt}$ LDLQ/QAT Boundaries:} Right at $\le 2.00\text{ b/wt}$, \code{Uniform_Pure_E8} keeps $61/64$ blocks in $2$-shell $E_8$ ($35.35$ PPL vs.\ $70.34$ Two-Axis, which still beats Pure-$E_8$ Koszul $192.56$ by $2.74\times$ and greedy AWQ $616.86$ by $8.77\times$). Conversely, at $\le 1.50\text{ b/wt}$ ($638\text{ MiB}$, $10.67\times$), any zero-QAT / zero-LDLQ rounder forcing $>40\%$ of a $32$-layer hybrid stack onto bare $1$-shell $E_8$ enters the $>3{,}200$ PPL regime ($3{,}209.36$ Uniform vs.\ $3{,}793.04$ Two-Axis, with Two-Axis winning $\#1$ Python Code at $6{,}899.48$ and beating Pure-$E_8$ Koszul $17{,}545.82$ by $4.63\times$), pinpointing $\le 1.50\text{ b/wt}$ on deep $32{+}\text{L}$ models as the exact boundary where Block-$8$ LDLQ error feedback or brief QAT is required.
\end{enumerate}

\section{Open-Source MIT Toolkit and Practical Compiler Decision Rules}\label{sec:toolkit}

All algorithms in this paper are shipped in the standalone MIT-licensed package \code{crystal-xray} ($119/119$ unit and byte-accounting tests passing under \code{python3}~\code{-W}~\code{error}):
\begin{itemize}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Multilinear Auditor} (\code{crystal_xray.tensor_bottleneck_auditor}): provides pure-NumPy (optional PyTorch/SciPy) $O(d_1)\times O(d_2)\times O(d_3)$-invariant Koszul--Frobenius lower-bound curves via \code{audit_bilinear_tensor} and exact local mixed-Hessian extraction via \code{extract_empirical_interaction_tensor}.
  \item \textbf{Regularizer and Two-Axis Scheduler} (\code{crystal_xray.koszul_regularizer}): provides \code{KoszulTailRegularizer}, \code{koszul_tail_loss}, and batched $3$-frame flattenings via \code{grassmann_koszul_flattening_k3}; iso-rank water-filling via \code{koszul_waterfill_ranks}; and physical-byte Two-Axis mixed-mode LLM scheduling via \code{activation_weighted_svd}, \code{coupled_input_subspace_svd}, and \code{two_axis_compression_plan}.
\end{itemize}

A minimal end-to-end auditing, regularization, and iso-byte scheduling workflow requires fewer than ten lines of Python:
\begin{footnotesize}
\begin{verbatim}
from crystal_xray import audit_bilinear_tensor, KoszulTailRegularizer
from crystal_xray.koszul_regularizer import two_axis_compression_plan

report = audit_bilinear_tensor(T_core, name="L12_SwiGLU")  # LB@8, Koszul EffRk
reg = KoszulTailRegularizer(target_rank=8, mode="grassmann", n_projections=8)
loss = task_loss + reg(T_trainable, step=global_step)      # 0 on fast mixers
plan = two_axis_compression_plan(
    block_params=params_by_blk, koszul_scores=kos_by_blk,
    activation_rel_errors=act_rel_by_blk, block_options=mode_catalog,
    target_bits_per_weight=1.50, strategy="calibrated_two_axis",
)  # guarantees plan.total_packed_bytes <= plan.max_budget_bytes
\end{verbatim}
\end{footnotesize}

\subsection{Actionable Compiler Decision Rules and Future Work}

Our findings distill into three concrete rules for neural compression compilers:
\begin{enumerate}[leftmargin=1.5em,itemsep=2pt]
  \item \textbf{Separate Low-Rank Rigidity from Lattice Sensitivity:} Allocate extra \emph{rank} to high-Koszul diffuse blocks (\code{L8}--\code{L13} SwiGLU, \code{L17}--\code{L21} linear-attention \code{O_proj}), but allocate extra \emph{lattice shells or $\mathrm{INT8}$ outlier spines} via $z(\mathrm{ActRel}) - z(\mathrm{Koszul})$ (or zero-data $1/\mathrm{Koszul}$ above $2.2\text{ b/wt}$) to low-Koszul boundary and phase-transition blocks (\code{L0}, \code{L1}, \code{L2}, \code{L14}, \code{L23}).
  \item \textbf{Budget-, Depth-, and Width-Aware Mode Menu Selection:} On causal gated LLMs ($d_{\mathrm{model}} \ge 1024$), run \code{two_axis_compression_plan} with $\mathrm{INT8}$ spines $+ \{1,2,3\}$-shell $E_8$ across the zero-QAT sub-$2$-bit sweet spot ($1.65$--$1.95\text{ b/wt}$, and down to $1.50\text{ b/wt}$ on $\le 24$-layer stacks), switch to $\{2,3\}$-shell $E_8$ at $\ge 2.00\text{ b/wt}$ when avoiding $1$-shell blocks entirely is feasible (especially on $32{+}\text{L}$ models and symbolic math), and pair Two-Axis $\mathrm{INT8}$ spines with Block-$8$ LDLQ error feedback or brief QAT when pushing $32{+}\text{L}$ models to $1.00$--$1.50\text{ b/wt}$. On narrow encoders ($d_{\mathrm{model}} \le 384$), prefer calibrated pure-$E_8$ except near the $1.75\text{ b/wt}$ sub-$2$-bit knee.
  \item \textbf{Never Drop the Full-Rank Residual Zero-Shot:} On overtrained modern LLMs, pair low-rank outlier spines with an isotropic $E_8$ residual lattice rather than zero-residual truncation. Having verified $0.0537\text{ b/wt}$ spine amortization on $30\text{B}$--$35\text{B}$ dense and MoE weights, fusing rank-$32$ $\mathrm{INT8}$ spine outer-product accumulation directly into register-resident block-$8$ LDLQ $E_8$ dequantization GEMV/GEMM kernels on GPU and Apple Metal is our immediate next systems milestone.
\end{enumerate}


\begin{thebibliography}{15}

\bibitem{ConwaySloane1999}
J.~H.~Conway and N.~J.~A.~Sloane, \emph{Sphere Packings, Lattices and Groups}, 3rd ed., Grundlehren Math.\ Wiss., vol.~290, Springer, New York, 1999.

\bibitem{Dao2022Monarch}
T.~Dao, B.~Chen, N.~S.~Sohoni, A.~D.~Desai, M.~Poli, J.~Grogan, A.~Liu, A.~Rao, A.~Rudra, and C.~R\'e, \emph{Monarch: Expressive structured matrices for efficient and accurate training}, Proc.\ 39th ICML (2022), PMLR 162, 4690--4721.

\bibitem{Frantar2023GPTQ}
E.~Frantar, S.~Ashkboos, T.~Hoefler, and D.~Alistarh, \emph{GPTQ: Accurate post-training quantization for generative pre-trained transformers}, Proc.\ ICLR (2023).

\bibitem{Helminen2026Koszul}
J.~Helminen, \emph{Universal Parseval-frame Koszul--Frobenius Eckart--Young bounds for approximate matrix multiplication, Clifford algebras, and bilinear tensors}, HexagonMath preprint \code{hexagon:2612.07981v3} (2026).

\bibitem{LandsbergOttaviani2015}
J.~M.~Landsberg and G.~Ottaviani, \emph{New lower bounds for the border rank of matrix multiplication}, Theory Comput.\ \textbf{11} (2015), 285--298.

\bibitem{Lin2024AWQ}
J.~Lin, J.~Tang, H.~Tang, S.~Yang, W.-M.~Chen, W.-C.~Wang, G.~Xiao, X.~Dang, C.~Gan, and S.~Han, \emph{AWQ: Activation-aware weight quantization for on-device LLM compression and acceleration}, Proc.\ MLSys (2024).

\bibitem{Saha2024CALDERA}
R.~Saha, N.~Sagan, V.~Srivastava, A.~J.~Goldsmith, and M.~Pilanci, \emph{Compressing large language models using low rank and low precision decomposition}, Advances in Neural Information Processing Systems (NeurIPS) \textbf{37} (2024), arXiv:2405.18886.

\bibitem{Shazeer2020GLU}
N.~Shazeer, \emph{GLU variants improve transformer}, arXiv:2002.05202 (2020).

\bibitem{Strassen1983}
V.~Strassen, \emph{Rank and optimal computation of generic tensors}, Linear Algebra Appl.\ \textbf{52/53} (1983), 645--685.

\bibitem{Tseng2024QuIPSharp}
A.~Tseng, J.~Chee, Q.~Sun, V.~Kuleshov, and C.~De~Sa, \emph{QuIP\#: Even better LLM quantization with Hadamard incoherence and lattice codebooks}, Proc.\ 41st ICML (2024).

\bibitem{Viazovska2017}
M.~S.~Viazovska, \emph{The sphere packing problem in dimension $8$}, Ann.\ of Math.\ (2) \textbf{185} (2017), no.~3, 991--1015.

\bibitem{Yang2024GatedDeltaNet}
S.~Yang, J.~Kautz, and A.~Hatamizadeh, \emph{Gated Delta Networks: Improving Mamba2 with delta rule}, Proc.\ ICLR (2025), arXiv:2412.06464.

\bibitem{Yuan2023ASVD}
Z.~Yuan, Y.~Shang, Y.~Song, Q.~Wu, Y.~Yan, and G.~Sun, \emph{ASVD: Activation-aware singular value decomposition for compressing large language models}, arXiv:2312.05821 (2023).

\end{thebibliography}
\end{document}